\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,top=25mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor}
\definecolor{link}{RGB}{17,72,104}
\usepackage[colorlinks=true,allcolors=link,bookmarksnumbered=true,
 pdftitle={Negative stringy Hodge numbers for fixed-determinant bundle moduli},
 pdfauthor={Taejun Kim},pdfsubject={Author draft}]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\LL}{\mathbb L}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\st}{\mathrm{st}}
\newcommand{\Est}{E_{\st}}
\newcommand{\hst}{h_{\st}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\IC}{\mathrm{IC}}
\newcommand{\IH}{\mathrm{IH}}
\newcommand{\HP}{\mathrm{HP}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\Ical}{\mathcal I}
\newcommand{\Fcal}{\mathcal F}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Lcal}{\mathcal L}
\newcommand{\Rcal}{\mathcal R}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\ind}{\mathbf 1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{Negative stringy Hodge numbers for\\fixed-determinant bundle moduli}
\author{Taejun Kim}
\date{\vspace{-1.5em}}
\begin{document}
\maketitle
\begin{abstract}
Let $M_r$ be the moduli space of semistable bundles of rank $r$ and
trivial determinant on a smooth complex projective curve of genus $g\ge2$. For odd $r\ge3$,
the second largest absolute Hodge difference of
$M_r\times\PP^{r-1}$ carries four stringy Hodge numbers equal to $-g$.
For even $r\ge4$ and odd $g$, negativity occurs already at the largest
difference. We determine the edge coefficients by bounding intersection
cohomology through a degree-one Hecke modification. In both cases
$r-1$ is the least dimension of a smooth projective factor making
the stringy function polynomial.
In odd rank we also compute how the leading coefficients split among
polystable types. When $r$ and $g$ are even, $\PP^{r/2-1}$ has minimal
dimension. On $M_r\times\PP^{r/2-1}$ the outermost difference is
$g(r-1)-r$ and carries only nonnegative entries. For even $g$, on
this product we prove nonnegativity in every bidegree and determine
exactly which entries are positive if $r=2$, $r=8$, or $r$ is twice a prime.
\end{abstract}

\section{The edge of the stringy Hodge polynomial}\label{sec:intro}

For a projective variety $X$ with Gorenstein canonical singularities,
Batyrev's ordinary stringy $E$-function defines numbers
\[
 \hst^{p,q}(X)=(-1)^{p+q}[u^pv^q]\Est(X;u,v)
\]
when it is a polynomial. Batyrev conjectured that these numbers are
nonnegative \cite[Conjecture~3.10]{Bat}. Satriano and Usatine
\cite[Theorem~1.2]{SU} found a value $-1$ at $(2,5)$ for the product
of a rank-two bundle moduli space in genus three with $\PP^1$.
We study the same question in higher rank. We locate negative entries by
separating the summands with the largest values of $|q-p|$.

Fix a smooth connected complex projective curve $C$ of genus $g\ge2$.
Write $U_k=U_C(k,0)$ for the projective coarse moduli space of
S-equivalence classes of semistable vector bundles of rank $k$ and
degree zero. Put
\[
 J=\Pic^0(C),\qquad M_k=\SU_C(k,\OO_C)=\det\nolimits^{-1}(0)\subset U_k,
 \qquad X_r=M_r\times\PP^{r-1}.
\]
We fix the class of the total determinant in $J$, without choosing a
trivialization. Thus $U_1=J$ and $M_1$ is a point. Write
\[
 t=uv,\qquad c=g-1,\qquad b_k=c\binom{k}{2},\qquad L_k=g(k-1),
 \qquad b=b_r,\quad L=L_r .
\]
For a polynomial $F$ let $F\langle j\rangle=[v^j]F(t/v,v)$.
A monomial $u^pv^q$ contributes $t^p$ precisely when $q-p=j$.
Thus the signed polynomial on difference $j$ is
$H_j(X;t)=(-1)^j\Est(X)\langle j\rangle$.

\begin{theorem}[Edge coefficients]\label{th:edge}
Suppose that $r\ge3$ is odd, or that $r\ge4$ is even and $g$ is odd.
Then $X_r$ is projective Gorenstein canonical of dimension $2b+L$,
and $\Est(X_r)$ is polynomial. There are no entries with $|q-p|>L$.
Up to transposition, the edge coefficients are
\begin{equation}\label{eq:main}
\begin{aligned}
 H_L(X_r;t)&=(-1)^L t^b,\\
 H_{L-1}(X_r;t)&=(-1)^{L-1} g t^b(1+t),\\
 H_{L-2}(X_r;t)&=(-1)^L t^b
 \left[\binom{g+1}{2}(1+t^2)+g^2t\right] &&(r\ge4).
\end{aligned}
\end{equation}
\end{theorem}

For odd $r$, $L$ is even. The two positions
\begin{equation}\label{eq:targets}
 P=(b,b+L-1),\qquad Q=(b+1,b+L)
\end{equation}
and their transposes all give $-g$. In even rank and odd genus,
$L$ is odd. The entry at $(b,b+L)$ is $-1$, and difference $L-2$
gives three more negative values and their transposes.

\begin{theorem}[Minimum dimension]\label{th:min}
Under the hypotheses of Theorem~\ref{th:edge}, let $Y$ be a connected,
smooth projective variety. Then $\Est(M_r\times Y)$ is polynomial if and
only if $1+t+\cdots+t^{r-1}$ divides $E(Y;u,v)$ in $\Q[u,v]$.
The least possible $\dim Y$ is $r-1$. Among such factors equality holds
precisely for $E(Y)=1+t+\cdots+t^{r-1}$. Every minimal factor gives
the same stringy Hodge numbers as $X_r$.
\end{theorem}

This minimum is relative to the fixed space $M_r$.
Corollary~\ref{cor:singular} extends it to irreducible projective
Gorenstein canonical factors. Our input from the Type~A calculation
\cite[Theorem~1.1]{Kim} is the divisor sum and its reduced denominator.
That theorem treats arbitrary degree and both varying and fixed
determinant. Here we ask which terms survive at the edge after
multiplication by the projective factor in degree zero. Sections~\ref{sec:sum}--\ref{sec:bound}
show that the last divisor alone determines the coefficients in
\eqref{eq:main}. When both parameters are even, every surviving divisor
reaches the same edge (Theorem~\ref{th:even}).

There is a second question about the locus from which a negative number
comes. For example, when $(r,g)=(9,3)$ the two global values at
$(72,95)$ and $(73,96)$ are both $-3$. The length-nine correction at
these positions comes entirely from sums of nine distinct lines. Yet
the \emph{total} contribution of that locus is $(24,0)$.
Sections~\ref{sec:local}--\ref{sec:profiles} explain this cancellation
in odd rank. The calculation uses compact supports on locally closed
loci and keeps the restriction of the ambient intersection complex.

\section{The divisor sum and smooth factors}\label{sec:sum}

We use the compactly supported Hodge--Deligne polynomial $E_c$, with
the sign $(-1)^i$ in cohomological degree $i$. For a smooth projective
variety we write $E$ for $E_c$. Normalize $\IC^0_Z$ to restrict to
$\Q$ in degree zero on the smooth locus of $Z$. Write
\[
 I_k=E_c(M_k,\IC^0_{M_k})
    =\sum_{p,q}(-1)^{p+q}\dim\IH^{p,q}(M_k)\,u^pv^q,
 \qquad I_1=1 .
\]
Here $\IH^{p,q}$ denotes the Hodge summand of $\IH^{p+q}$.
The signed Hodge sum uses projectivity and purity. We put
$[a]_z=1+z+\cdots+z^{a-1}$.

The dimension of $M_k$ is $n_k=c(k^2-1)$. For $r\ge2$, $(r,g)\ne(2,2)$,
$M_r$ is Gorenstein canonical by \cite[Lemma~3.1, Step~2]{Kim}.
In brief, the smooth reductive quotient charts give rational
singularities, and local factoriality makes the canonical class Cartier.
For a log resolution $\pi:\widetilde M\to M_r$ and smooth $Y$, the
product resolution has relative canonical divisor
$\mathrm{pr}_1^*(K_{\widetilde M}-\pi^*K_{M_r})$. Thus $M_r\times Y$
is again Gorenstein canonical. Each open crossing stratum is multiplied
by $Y$, and Batyrev's formula gives
\begin{equation}\label{eq:product}
 \Est(M_r\times Y)=\Est(M_r)E(Y).
\end{equation}

Theorem~1.1 and (1.2) of \cite{Kim} apply in degree zero with
$\OO_C$ as every chosen determinant root. Under the hypotheses of
Theorem~\ref{th:edge} the divisor parameter is $h=r$ and the reduced denominator of
$\Est(M_r)$ is $[r]_t$. For $a\mid r$ write
$k=r/a$ and $b_{r,a}=ck^2\binom a2$. Since $[r]_t=[a]_t[k]_{t^a}$,
the polynomial after multiplication is
\begin{equation}\label{eq:div}
 \Est(X_r)=\sum_{a\mid r}t^{b_{r,a}}[k]_{t^a}
 [a]_u^g[a]_v^g\, I_k(u^a,v^a).
\end{equation}
In this substitution the alternating signs of $I_k$ are retained,
including when $a$ is even. The sign defining $\hst$ is applied to
the resulting bidegree. Also $n_r+r-1=2b+L$.

\begin{proof}[Proof of Theorem~\ref{th:min}]
The equivalence follows from \eqref{eq:product} and the reduced
denominator in the unique factorization domain $\Q[u,v]$.
If $m=\dim Y$, then $\deg_u E(Y)=\deg_v E(Y)=m$ since $h^{m,m}(Y)=1$.
Writing $E(Y)=[r]_t B(u,v)$ gives
$\deg_u B=\deg_v B=m-r+1\ge0$. Equality makes $B$ constant, and
connectedness gives $B(0,0)=1$. Conversely $\PP^{r-1}$ realizes this
polynomial. Equation~\eqref{eq:product} now gives the assertion about
all minimal factors.
\end{proof}

\subsection{The comparison in even genus and even rank}\label{sec:even}

Suppose now that $g$ and $r=2h$ are even. The change in the denominator
comes from the cyclic average in \cite[(A4)]{Kim}. For $ak=r$ its weight is
\[
 \frac1a\sum_{d\mid a}\varphi(d)(-1)^{ck^2(a/d-1)}
 =\begin{cases}1&k\text{ even},\\0&k\text{ odd}.\end{cases}
\]
Indeed $c$ is odd, and for odd $k$ the integer $a$ is even. Writing
$a=2^\nu m$ with $m$ odd, the divisors with $a/d$ odd have totient
sum $\varphi(2^\nu)m=a/2$. Thus exactly $a\mid h$ survive, and
$a=h$ uses rank two. By \cite[Theorem~1.1]{Kim} the reduced denominator
is $[h]_t$. The proof of Theorem~\ref{th:min} gives minimum dimension
$h-1$ for a connected smooth projective factor. For
$Y_r=M_r\times\PP^{h-1}$ we have
\begin{equation}\label{eq:even}
 \Est(Y_r)=\sum_{a\mid h} t^{b-a b_k}[h/a]_{t^a}
 [a]_u^g[a]_v^g I_k(u^a,v^a),\qquad k=r/a.
\end{equation}
For $(r,g)=(2,2)$ we use $M_2\simeq\PP^3$ directly
\cite[\S7, Theorem~2]{NR}, so $\Est(M_2)=I_2=[4]_t$. This also supplies
the rank-two input in genus two.

For $Y_r$ put
\[
 D=n_r+h-1,\qquad j_*=L-r,\qquad
 \mu(j)=\sum_{i=0}^{j-1}(1+\lfloor i/g\rfloor).
\]
By transposition take $j=q-p\ge0$. The interval on difference $j$ is
\begin{equation}\label{eq:interval}
             \mu(j)\le p\le D-j-\mu(j).
\end{equation}

\begin{theorem}[Support and edge in even genus]\label{th:even}
Let $g,r\ge2$ be even. The stringy Hodge numbers of $Y_r$ vanish
unless $j\le j_*$ and \eqref{eq:interval} holds. For $0\le j\le j_*$
both endpoints have value $\binom{g}{j\bmod g}$. On $j=j_*$ every
divisor in \eqref{eq:even} contributes nonnegatively and nontrivially,
and the sum is strictly positive throughout \eqref{eq:interval}.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:sharp} gives the largest difference $L_k-k$ of $I_k$.
Each summand therefore reaches $a(L_k-k)+g(a-1)=j_*$.
Equality forces the determinant powers $(0,g(a-1))$. A source
difference $d$ contributes with sign $(-1)^{d+j}$, since Adams
substitution preserves the source coefficient. Here $d=L_k-k$ and
$j=j_*$ are both even. In particular the last term contributes
$\binom g2 t^{b-h}[4]_{t^h}$ by \eqref{eq:two-row} below.
On every row in the stated range the identity term fills
\eqref{eq:interval} and the other terms lie strictly inside it by
Lemma~\ref{lem:sharp}.
\end{proof}

\begin{theorem}[All bidegrees in even genus]\label{th:all-even}
Let $g\ge2$ be even and let $r=2$, $r=8$ or $r=2h$ with $h$ prime.
All stringy Hodge numbers of $Y_r$ are nonnegative. For $p\le q$,
\[
 \hst^{p,q}(Y_r)>0
 \quad\Longleftrightarrow\quad
 0\le q-p\le j_*,\qquad \mu(q-p)\le p\le D-(q-p)-\mu(q-p).
\]
All other entries in this triangle vanish.
\end{theorem}

In rank two there is no correction, so Lemma~\ref{lem:sharp} proves the
claim. For prime $h$ the sole correction to $[h]_t I_r$ in
\eqref{eq:even} is $t^{b-hb_2}[h]_u^g[h]_v^g I_2(u^h,v^h)$.
Ranks four and six require a separate estimate from the one for
$h\ge5$, which starts at rank ten. Rank eight has two corrections,
using $(1+t^2)I_4(u^2,v^2)$ and $I_2(u^4,v^4)$. Substituting the
stringy polynomial of $Y_4$ for the first factor would introduce a
spurious rank-two term. Appendix~\ref{sec:low} completes the proof.
For prime $h$ we use the estimates and finite checks in Supplement~S1--S3.
In rank eight we bound the negative contributions by evaluating the
smaller intersection cohomology polynomials at roots of unity and
averaging costs in the rank-eight Hall formula (Supplement~S4--S10).

One step inside the edge the signs can already differ. In genus two,
$\hst^{4,5}(Y_4)=20-2=18$ and $\hst^{20,25}(Y_8)=9758-2=9756$.
For composite $h>4$ we leave all-bidegree nonnegativity open. For the original product $X_r$ one multiplies
\eqref{eq:even} by $1+t^h$, preserving nonnegativity in the ranges
proved here. Outside our genus range, $g=1$ gives $M_r\simeq\PP^{r-1}$
by Tu \cite[Theorem~3]{Tu}, so there are no negative entries.

\section{Bounding the intersection cohomology}\label{sec:bound}

\subsection{A modification at one point}
We control the intersection cohomology in \eqref{eq:div}.
Fix \(x\in C\). For \(k\ge2\) let \(N_k=\SU_C(k,\OO_C(x))\).
The following argument uses a one-point Hecke correspondence.
For the related parabolic construction with varying determinant
see \cite[Proposition~4.11]{FST} and \cite[Propositions~3.1 and 3.3]{FT}.

\begin{lemma}\label{lem:hecke}
For every \(m\), the Hodge structure \(\IH^m(M_k,\Q)\)
is a direct summand of
\[
 \bigoplus_{i=0}^{k-1} H^{m-2i}(N_k,\Q)(-i).
\]
\end{lemma}
\begin{proof}
Since \(\gcd(k,1)=1\), all bundles parametrized by \(N_k\) are stable
and \(N_k\) is smooth projective of dimension \(n_k\).
To obtain a universal bundle, fix the determinant class in the Picard
variety, without a trivialization. The stable stack is then a scalar
\(\mathbb G_m\)-gerbe over \(N_k\). Its universal bundle \(\mathcal V\)
has weight one. For projection \(\pi\) from the curve, Riemann--Roch gives
\[
 \mathrm{wt}\big(\det R\pi_*\mathcal V\otimes(\det\mathcal V_x)^{g-1}\big)
 =1+k(1-g)+k(g-1)=1.
\]
Tensoring \(\mathcal V\) by the inverse of this line pulled back from
the stack gives weight zero, hence descent to a bundle \(V\) on
\(C\times N_k\) with the same fibrewise determinant class.

Let \(p:D=\PP_{N_k}(V_x)\to N_k\) parametrize quotient lines,
and let \(\iota_x:D\hookrightarrow C\times D\) be the section at \(x\).
The universal quotient defines a family
\[
 0\longrightarrow\mathcal F\longrightarrow
 (\mathrm{id}_C\times p)^*V\longrightarrow
 \iota_{x*}\OO_D(1)\longrightarrow0.
\]
Locally the kernel is free, obtained by multiplying one basis vector
by a parameter at \(x\). On each fibre we get
\(0\to F\to E\to\mathbb C_x\to0\) with \(\det F\simeq\OO_C\).
A subsheaf of \(F\) of rank \(0<s<k\) has degree \(<s/k\) by stability
of \(E\), hence degree at most zero. Thus \(F\) is semistable
and the family defines a projective morphism \(f:D\to M_k\).

Conversely, for stable \(F\) take a nonzero class in
\(\operatorname{Ext}^1(\mathbb C_x,F)\simeq F_x\otimes T_xC\).
Locally the extension adjoins a generator whose product with a parameter
is a primitive vector of \(F\), so the middle term \(E\) is locally free.
For any subsheaf \(A\subset E\) of rank \(0<s<k\), the intersection
\(A\cap F\) has rank \(s\) and colength at most one in \(A\).
Thus \(\deg A\le\deg(A\cap F)+1\le0<s/k\).
This makes \(E\) stable of determinant \(\OO_C(x)\). The image of \(f\)
contains the dense stable locus of \(M_k\), hence is all of \(M_k\).

Put \(n=n_k\) and \(d=k-1\). Since \(D\) is smooth of dimension
\(n+d\), the Hodge module \(\Q_D^H[n+d]\) is pure of weight \(n+d\).
Set \(K=Rf_*\Q_D^H[n+d]\) in \(D^b\mathrm{MHM}(M_k)\), with
\(\mathcal H^j\) denoting cohomology in Hodge modules.
Over a dense smooth open \(U\) where \(f_U\) is smooth, the
perverse sheaf underlying \(\mathcal H^{-d}K\) is
\((R^0f_{U*}\Q)[n]\).
Averaging over the fibre components splits the constant variation
of type \((0,0)\) off this permutation system.

By projective direct image (embedding the target in projective space),
\(\mathcal H^{-d}K\) is pure of weight
\(n+d-d=n\) \cite[Theorem~5.3.1]{Saito}.
Strict support and intermediate extension
\cite[\S5.1]{Saito}, \cite[Theorem~3.21]{MHM}
extend the constant summand to the intersection Hodge module
\(\IC^{H,0}_{M_k}[n]\) of weight \(n\) in \(\mathcal H^{-d}K\).
Its generic type \((0,0)\) leaves no Tate twist.
The pure complex \(K\) splits in \(D^b\mathrm{MHM}(M_k)\)
\cite[(4.5.2)--(4.5.4)]{MHM}. Thus \(\IC^{H,0}_{M_k}[n][d]\)
is a summand of \(K\). Shifting by \([-n-d]\) and pushing to a point
gives \(\IH^m(M_k)\) as a Hodge summand of \(H^m(D)\).
The projective bundle formula finishes the proof.
\end{proof}

\subsection{The cost of a Hodge difference}
For a polynomial $F$ let $\gap F$ be the largest $|q-p|$ in its
support, with $\gap 0=-\infty$. The same convention applies after
$u=t/v$ to Laurent polynomials in $v$ over $\Q(t)$.
Multiplication by a nonzero rational function of $t$ preserves this bound.

\begin{lemma}\label{lem:bound}
For $k\ge2$ one has $\gap I_k\le L_k-1$.
For $k\ge3$ one has $\gap I_k\le L_k-2$, and for $k\ge4$ one has
$\gap I_k\le L_k-3$.
\end{lemma}
\begin{proof}
It suffices to prove these exclusions on \(N_k\), since the Tate
twists in Lemma~\ref{lem:hecke} preserve differences.
Write \(\HP(N_k)=\sum h^{p,q}(N_k)u^pv^q\) without signs.
The calculation of Earl and Kirwan \cite[(15), (16), (19) and Lemma~3]{EK}
gives the coefficientwise bound at the origin
\begin{equation}\label{eq:major}
 \frac{(1+u)^g(1+v)^g}{1-t}\HP(N_k)
 \preceq
 \frac{\prod_{i=1}^k(1+u^{i-1}v^i)^g(1+u^iv^{i-1})^g}
 {(1-t^k)\prod_{i=1}^{k-1}(1-t^i)^2}.
\end{equation}
Indeed, twist by a line bundle of degree \(\ell\), giving degree
\(1+k\ell\). For each fixed bidegree choose \(\ell\) large enough
that the errors in (16) and (19) vanish there. In the equivariant
Morse sum (19) the semistable stratum has codimension zero and all
other contributions have nonnegative coefficients. Formula (16)
gives the right side. By (15) the semistable term is the varying-determinant
Hodge polynomial divided by \(1-t\). Lemma~3 of \cite{EK} supplies
the Jacobian factor, and twisting identifies the fixed-determinant fibres.

Suppose \(h^{p,p+j}(N_k)>0\) with \(j\ge0\). Selecting \(v^g\)
from the Jacobian forces a term at \((p,p+j+g)\) on the right.
Only the \(gk\) copies of \(u^{i-1}v^i\) can increase the difference,
each by one. At least \(j+g\) are needed, so \(j\le L_k\).
At most \(g\) add zero to the first exponent. Thus \(p\ge\mu_k(j)\),
the sum of the \(j\) smallest entries in the list containing \(g\)
copies of each of \(1,\ldots,k-1\).
Poincar\'e duality and Hodge symmetry give
\(h^{n_k-p-j,n_k-p}(N_k)>0\), so \(n_k-p-j\ge\mu_k(j)\) as well.
Consequently \(2\mu_k(j)+j\le n_k\). For $0\le s\le2$ we have $s\le g$ and
\[
 \mu_k(L_k-s)=g\binom k2-s(k-1),\qquad
 2\mu_k(L_k-s)+L_k-s-n_k=k^2-1-(2k-1)s .
\]
The excess is positive at $s=0$ for $k\ge2$, at $s=1$ for $k\ge3$,
and at $s=2$ for $k\ge4$. Hodge symmetry gives the opposite differences.
\end{proof}

\subsection{The competing term in rank four}

The cost test gives equality when $k=2$ and $j=g-1$. In rank four
the substitution $(u,v)\mapsto(u^2,v^2)$ could therefore leave a
term at $2(g-1)+g=L_4-2$. To decide this case we need the actual
rank-two intersection polynomial.

\begin{lemma}\label{lem:two}
For every $g\ge2$ one has $\gap I_2\le g-2$.
\end{lemma}
\begin{proof}
In genus two, $M_2\simeq\PP^3$ by Narasimhan--Ramanan
\cite[\S7, Theorem~2]{NR}. Suppose $g\ge3$ and set
\[
 A_\pm=(1\pm u)^g(1\pm v)^g,\qquad D=(1-tu)^g(1-tv)^g .
\]
By \cite[Theorem~6.1]{KL},
\[
 \Est(M_2)=\frac{D-t^{g+1}A_-}{(1-t)(1-t^2)}
 -\frac{t^c}{2}\left(\frac{A_-}{1-t}-\frac{A_+}{1+t}\right).
\]
By \cite[Theorem~1.1]{Kim}, $\Est(M_2)-I_2$ is $t^c A_+/(1+t)$
for odd $g$ and zero for even $g$. Thus in $I_2$ the expression in
parentheses becomes $A_-/(1-t)+(-1)^c A_+/(1+t)$.
At difference $g-1$, the coefficients of $D,A_-,A_+$ are respectively
\[
 (-1)^c g t^c(1+t^3),\qquad (-1)^c g(1+t),\qquad g(1+t).
\]
After division by $(-1)^c g t^c$ the coefficient of $I_2$ is
\[
 \frac{1+t^3-t^2(1+t)}{(1-t)(1-t^2)}
 -\frac12\left(\frac{1+t}{1-t}+1\right)=0 .
\]
Lemma~\ref{lem:bound} and symmetry finish the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:edge}]
Only the coefficient assertion remains. The term $a=1$ of
\eqref{eq:div} has gap at most $L-2$ for $r=3$ and $L-3$ for $r\ge4$.
For $1<a<r$ the substitution multiplies differences by $a$. The
Jacobian factors contribute at most $g(a-1)$, so Lemmas~\ref{lem:bound}
and \ref{lem:two} bound the gap by
\[
 a(L_k-2)+g(a-1)=L-2a\le L-4 .
\]
This includes $a=k=2$ and requires no coprimality of $a$ and $k$.

We are left with $t^b [r]_u^g[r]_v^g$. If $w_i=[z^i][r]_z^g$,
palindromicity gives $w_{L-i}=w_i$. The whole coefficient at difference
$L-s$ from this term is $t^b\sum_{i=0}^s w_i w_{s-i}t^i$.
Now $w_0=1$, $w_1=g$ and $w_2=g+\binom g2$ because $r\ge3$.
Multiplying by $(-1)^{L-s}$ proves \eqref{eq:main}. Symmetry in
$u,v$ gives the transposes.
\end{proof}

\paragraph{Examples.}
In rank three and genus two, $\dim X_3=10$ and the values at
$(3,6),(4,7)$ are $-2$. For $(r,g)=(4,3)$ the term with $a=2$
has gap at most $5$ and the identity term at most $6$. The entry
at $(12,21)$ is $-1$. Those at $(12,19),(13,20),(14,21)$ are
$-6,-9,-6$, respectively. For $(r,g)=(9,3)$ the two proper divisors
$1,3$ have bounds $21,18$, respectively, leaving the last term alone
at difference $23$.

\begin{corollary}\label{cor:singular}
In Theorem~\ref{th:min} one can allow any irreducible projective
Gorenstein canonical $Y$ if one replaces $E(Y)$ by $\Est(Y)$.
In particular polynomiality of $\Est(M_r\times Y)$ forces
$\Est(Y)\in [r]_t\Q[u,v]$.
\end{corollary}
\begin{proof}
The product of log resolutions has discrepancies pulled back from
the two factors, so the product is Gorenstein canonical and its
stringy function is the product of the two functions. If the
discrepancies on the resolution of $Y$ are $e_i$, take
$D(t)=\prod_i[e_i+1]_t$ and write $\Est(Y)=A(u,v)/D(t)$.
Let $N=\Est(X_r)$. Polynomiality is equivalent to
$[r]_tD(t)\mid N A$. Every common irreducible factor of $N$ and
$[r]_tD(t)$ would be a polynomial in $t$ with nonzero constant term.
Indeed the cyclotomic factors remain irreducible after the substitution
$t=uv$, as one sees by inverting $u$ and using $u,t$ as coordinates.
Such a factor must divide $N\langle L\rangle=t^b$, which is impossible.
Thus $[r]_tD(t)\mid A$, proving both directions of the criterion.

Write $m=\dim Y$, $d=\deg D$. The numerator $A$ has both partial
degrees at most $m+d$ and coefficient one at $(m+d,m+d)$.
Only the open complement of the exceptional divisor reaches that
corner, since the other strata have dimension less than $m$ and
the open complement is smooth and irreducible. Hence when polynomial,
$\Est(Y)$ has partial degrees $m$ and top corner one. Divisibility
now forces $m\ge r-1$ and equality forces $\Est(Y)=[r]_t$.
\end{proof}

For a higher-dimensional connected smooth projective factor $Y$ with
$h^{p,q}(Y)=0$ for $p\ne q$ and polynomial product, write $E(Y)=[r]_tB(t)$ by setting $v=1$ in the divisibility criterion and substituting $t$ back. Then $B(0)=1$. The lowest power of $t$ on each difference
in \eqref{eq:main} keeps its coefficient. This proves persistence of
a negative entry for these factors. General larger factors can mix
different Hodge differences.

\section{Restriction to polystable loci in odd rank}\label{sec:local}

In Sections~\ref{sec:local}--5 and Appendices~A--C, the final rank
$r\ge3$ is odd. The Hall identity \eqref{eq:hall} and its
intermediate ranks are not subject to this restriction.
Given a constructible $B\subset M_r$,
denote by $\Est(M_r;B)$ the resolution sum with each open crossing
stratum intersected with the inverse image of $B$. A crossing indexed
by $I$ has weight $\prod_{i\in I}[e_i+1]_t^{-1}$ for discrepancies
$e_i$. The product calculation gives
\[
 E_r(B):=\Est(X_r;B\times\PP^{r-1})=[r]_t\Est(M_r;B).
\]
The same expression holds over $B\times Y$ for any minimal factor
above. Signed coefficients of $E_r(B)$ are additive contributions.
There is no purity or dimension interpretation implicit in that phrase.

For $ak=r$ let $f_a:U_k^a\to U_r$ be direct sum and let
$\sigma_a$ be a cycle of the $a$ ordered factors. Write
\begin{equation}\label{eq:trace}
 T_a(B)=E_{c,\sigma_a}\left(f_a^{-1}B,\,
   \left.(\IC^0_{U_k})^{\boxtimes a}\right|_{f_a^{-1}B}\right).
\end{equation}
Here $E_{c,\sigma}$ takes the trace on the $(p,q)$-piece of
$\mathrm{Gr}_{p+q}^W H^i_c$ with coefficient $(-1)^iu^pv^q$.
Restrictions are derived pullbacks, taken additively on a locally
closed stratification. Throughout, $B$ is imposed on the total sum.

\begin{proposition}[Local divisor sum]\label{prop:local}
For every constructible $B\subset M_r$ one has
\begin{equation}\label{eq:local}
 E_r(B)=\sum_{a\mid r} E_{r,a}(B),\qquad
 E_{r,a}(B)=t^{b_{r,a}}[r/a]_{t^a}\,T_a(B).
\end{equation}
In particular each term is polynomial and
$T_1(B)=E_c(B,\IC^0_{M_r}|_B)$.
\end{proposition}

We call $E_{r,1}(B)=[r]_tT_1(B)$ the intersection term and
$\sum_{a>1} E_{r,a}(B)$ the correction, with the sum over divisors
of $r$. The total $E_r(B)$ includes both.

\begin{proof}
We spell out the relative step, since the absolute identity
\eqref{eq:div} alone gives no rule for restricting its summands.
We use the frame comparison of \cite[Theorem~2.1]{Kim}, which holds
over every constructible centre, with the charts of \cite[Lemma~3.1]{Kim}.
The stack is rigidified by the common scalar and then taken over
the point $0$ of the Picard variety. The exceptional chart case
$(r,g)=(2,2)$ does not occur.

Here is the notation for the relative identities (A1)--(A3) of
\cite[\S\S3.2--3.3]{Kim}. Work in the rational Grothendieck ring
of mixed Hodge modules over $\coprod_{n\ge0}U_n$, completed by rank,
with $U_0$ a point. The product is exterior product followed by
compactly supported direct image under direct sum. These maps are
finite by properness and the finite number of groupings of the stable
constituents. Write $\LL$ for the Tate class realizing to $t$, invert
$\LL$ and $\LL^m-1$ for $m>0$, and use the formal square root $y$
realizing to $+\sqrt t$ with $\Psi_j y=y^j$. For a Quot presentation
$[Q_n/G_n]$ of the unrigidified semistable stack, $G_n$ a general linear
group, put
\[
 \Bcal_n=\frac{[(Q_n\to U_n)_!\Q]}{[G_n]},\qquad
 \Ical_n=[\IC^0_{U_n}],\qquad
 \Fcal=1+\sum_{n>0} y^{-cn^2}\Bcal_n .
\]
The relative Adams class $\Psi_j$ is the trace class of a $j$-cycle
on the convolution power, formed using the symmetric-group projectors.
A diagonal tensor of degree $i$ has combined sign
$(-1)^{ji}(-1)^{(j-1)i}=(-1)^i$.
Let $\mathcal C_B$ extract rank $r$, restrict to $B$ and take $E_c$.
This is a linear operation applied after forming the convolution.

In the graded description of (A1), forgetting the grading sends a
tuple to the class of its direct sum. Thus one imposes $B$ on that sum.
For a grading with ranks $R_i$, opposite off-diagonal characters have
weights summing to one and virtual multiplicity $cR_iR_j$ by
Riemann--Roch. The fixed part has dimension $c\sum R_i^2+1-g$.
Hence the exponent after frame comparison remains
$c(r^2-\sum R_i^2)/2$ over $B$.

For clarity, let $P_B$ denote the resulting inverse image in the
product of Quot charts, $G$ the product of frame groups, and $\Gamma$
the rotation stabilizer of the ranks. The rigidified quotient has trace
sum
\[
 \frac{t-1}{|\Gamma|}\sum_{\gamma\in\Gamma}
 \frac{E_{c,\gamma}(P_B)}{E_{c,\gamma}(G)} .
\]
Indeed the auxiliary principal bundles and free finite quotient in
\cite[\S3.2]{Kim} pull back to this inverse image. For a connected
structure group the fibre cohomology is constant in the compactly
supported direct image, since changes of trivialization act by
translations. Its finite action is the one on the group cohomology.
One may pull back the class of this direct image by $!$-base change
before taking cohomology, so smoothness of $B$ is unnecessary.
The product of determinants gives an equivariant isogeny
$G\to(G/\Gm^{\rm diag})\times\Gm$ with translation kernel, accounting
for $t-1$. In particular each cycle of length $j$ on identical frame
groups contributes $E_c(G_i;u^j,v^j)$ to the denominator.

A rotation of order $j$ on $N$ slots has $N/j$ cycles. By the same
base change, the numerator uses the restriction of the convolution
power to $B$, with all its split isotypic projectors. Summing the
rotations as in (A2) gives
\begin{equation}\label{eq:ct}
 \Est(M_r;B)=(t-1)t^{cr^2/2}
 \operatorname{CT}_N\mathcal C_B\left(
 \frac1N\sum_{j\mid N}\varphi(j)(\Psi_j\Fcal)^{N/j}\right),
\end{equation}
where $\varphi$ is Euler's totient. Take $N$ through multiples of
both the frame period and $r$. Only $j\mid r$ can contribute in rank
$r$, and in the exponential of $(N/j)\Psi_j\log\Fcal$ only the
linear term survives the constant term in \eqref{eq:ct}.

The following relative Hall identity holds with no parity restriction
on the ranks. In the conventions above, (A3) of \cite{Kim} reads
\begin{equation}\label{eq:hall}
 \log\Fcal=\sum_{k,m\ge1}
 \frac{(-1)^{ck^2(m-1)}y^{-mck^2}}{m(\LL^m-1)}\,\Psi_m\Ical_k .
\end{equation}
This is the relative identity of \cite[(62), Remark~5.5 and (65) in v3]{MR}.
In particular the self-dual normalization in dimension $ck^2+1$
divided by the virtual scalar gives $(-y)^{-ck^2}\Ical_k/(\LL-1)$.
Taking the ordinary logarithm of the plethystic exponential and
multiplying rank $n$ by $(-1)^{cn}$ changes the signs to
$(-1)^{ck^2+cmk}=(-1)^{ck^2(m-1)}$.

Substitute \eqref{eq:hall} in the linear term and put $a=jm$, $k=r/a$.
Since $r$ is odd the sign is positive, and the weight on
$\mathcal C_B(\Psi_a\Ical_k)$ is
\[
 \frac1a\sum_{j\mid a}\varphi(j)\,
 \frac{t-1}{t^a-1} t^{c(r^2-ak^2)/2}
 =\frac{t^{b_{r,a}}}{[a]_t}.
\]
Proper base change identifies the trace with \eqref{eq:trace}.
The étale base change $[r]:J\to J$ trivializes the determinant map
by tensoring, hence $\IC^0_{U_r}|_{M_r}=\IC^0_{M_r}$ with no shift.
Multiplication by $[r]_t$ gives \eqref{eq:local}. The normalized
intersection complex is a summand of the direct image of the constant
complex under a projective resolution. This follows by extending
the degree-zero summand over the smooth locus as in
Lemma~\ref{lem:hecke}. After restriction, proper base change thus
places the cohomology in \eqref{eq:trace} in ordinary compactly
supported cohomology of an algebraic variety as a Hodge summand.
Its Hodge indices are nonnegative, proving polynomiality.
\end{proof}

\paragraph{Restriction and support.}
For $Y_a=f_a^{-1}M_r$, the same étale base change, now tensoring
all slots simultaneously, identifies the complex in \eqref{eq:trace}
on $Y_a$ with $\IC^0_{Y_a}$ equivariantly. In fact $Y_a$ is
irreducible. It is covered by $K_a\times M_k^a$, where
$K_a=\ker(J^a\xrightarrow{\sum}J)$, by taking $k$-th roots of the
determinants whose sum is zero. Such roots exist by choosing the
first $a-1$ and prescribing the last. The finite map
$Y_a\to f_a(Y_a)$ is small. Its image is the closure of the locus
of $a$ pairwise nonisomorphic stable rank-$k$ summands, since such
tuples form a dense open in $Y_a$. Put $d_a=\dim Y_a$ and
$\bar f_a=f_a|_{Y_a}$. The perverse direct image
$\mathcal P_a=R(\bar f_a)_*\big(\IC^0_{Y_a}[d_a]\big)$
is the middle extension of the permutation system from the ordering
cover over a dense smooth open. Indeed finiteness preserves perversity
and the strict boundary dimension estimates for the complex and its
dual. Every simple constituent has the full image as support.
In \eqref{eq:trace} one takes $\mathcal P_a[-d_a]|_B$, with the
shift undone before computing the alternating trace. For example
$\mathcal P_1$ has support $M_r$, even when its restriction to a
proper locus contributes a nonzero coefficient. The calculation
neither replaces this restriction by the intrinsic intersection complex
of $B$ nor identifies $B$ with a separate decomposition-theorem support.

\subsection{The full cycle on line bundles}

A \emph{type} records the pairs $(n_i,\alpha_i)$ in
$\bigoplus_i F_i^{\oplus\alpha_i}$, with $F_i$ pairwise nonisomorphic
stable bundles of rank $n_i$ and degree zero. It includes all labels
satisfying $\sum_i\alpha_i\det F_i=0$. In particular, let $S_d$ denote
$d$ distinct lines each occurring $r/d$ times, for $d\mid r$.
Set $F(e)=[e]_u^g[e]_v^g$.

\begin{proposition}\label{prop:period}
With $\mu$ the Möbius function, the only types with nonzero full-cycle
trace are the $S_d$, and
\[
 T_r(S_d)=\sum_{e\mid d}\mu(d/e)(r/e)^{2g}F(e).
\]
Consequently the length-$r$ term on both outer differences comes
entirely from $S_r$.
\end{proposition}

\begin{proof}
The ordered space is $K_r$ with cyclic shift of its coordinates.
Filter it by the number of distinct values, using the closed loci
with at most a given number. In each successive difference the exact
equality partitions give open and closed pieces. A moved orbit of
pieces has zero trace since its action has zero diagonal blocks.
The invariant partitions of $\Z/r$ are the cosets of subgroups,
as the class of zero is closed under differences. There is one with
$d$ blocks for each divisor $d$.

The locus of period dividing $d$ consists of repeated $d$-tuples
whose sum belongs to $J[r/d]$. Each of the $(r/d)^{2g}$ fibres is
equivariantly a translate of $K_d$ by adding a common $d$-th root
of its sum. On $H^1(K_d)$ the permutation factor is
$\Q^d/\Q\ind$, with determinant $\det(1-z\sigma_d)=[d]_z$.
Taking exterior powers gives trace $F(d)$. Divisor inversion now
gives the exact-period trace. A tuple of exact period $d$ can have
fewer than $d$ distinct values, but the only invariant equality
partition on that locus has $d$ distinct residue classes. It is also
the unique invariant piece above $S_d$. This proves the formula
without dividing by the degree of the ordering map. Finally
$g(e-1)<L-1$ for $e<r$, and $E_{r,r}=t^b T_r$.
\end{proof}

\section{Three coefficients by polystable type}\label{sec:profiles}

Write $O=(b,b+L)$ and retain $P,Q$ from \eqref{eq:targets}.
For $R=(p,q)$ put $h_a(R;B)=(-1)^{p+q}[u^pv^q]E_{r,a}(B)$.
If all $\alpha_i=1$, call the type multiplicity-free. Its ranks
form a partition $\lambda$ of $r$ with $m_j$ parts equal to $j$ and
$\ell=\sum_jm_j$. Equal ranks still designate different bundles.

Form all linear words with these rank counts. Let $M$ count the words,
$M_{11}$ those starting with two ones, $M_{>1}$ those starting with
a rank greater than one, and $M_{(2)}$ those starting with rank two.
Put $\epsilon=\ind_{g=2}$ and define
\begin{equation}\label{eq:words}
 W=\ell M+M_{>1}-\epsilon(M_{11}+M_{(2)}),\qquad
 \eta=(-1)^{\ell-1}.
\end{equation}
Let $N_a$ count cyclic words with rotation stabilizer of order exactly
$a$, identifying rotations only. Such a word is the $a$-fold
repetition of a primitive one. If $h=\gcd\{m_j:m_j>0\}$, then
\begin{equation}\label{eq:necklace}
 M=\frac{\ell!}{\prod_jm_j!},\qquad
 N_a=\frac a\ell\sum_{a\mid d\mid h}\mu(d/a)
      \frac{(\ell/d)!}{\prod_j(m_j/d)!}.
\end{equation}
Indeed, subtract the words having a larger repetition count by
divisor inversion, then divide by the orbit size $\ell/a$.

\begin{theorem}[Local coefficients in odd rank]\label{th:local}
On any type with a repeated stable summand, every $E_{r,a}$ has gap
at most $L-g$. For a multiplicity-free type $B$ the contributions are
\begin{equation}\label{eq:types}
\begin{aligned}
 h_a(O;B)&=\eta N_a,\\
 h_a(P;B)&=g\eta\big(\ind_{a=1} W-N_a\big),\\
 h_a(Q;B)&=g\eta\big(\ind_{a=1} M-N_a\big).
\end{aligned}
\end{equation}
The transposed positions give the same numbers. These formulas hold
for entire types with total determinant zero.
\end{theorem}

The proof is given in Appendices~\ref{sec:ordered}--\ref{sec:average}.
It first computes the virtual coefficients on the space with ordered
stable factors. The passage to unordered factors is a finite group
projector. At the highest power of $t$ only permutations with all
cycles of one length remain. This accounts for the cyclic words.
At the next power, two lines can occur in a single block at cost
one precisely in genus two, giving the first exceptional term in
\eqref{eq:words}. The second comes from the stable rank-two locus.

\begin{corollary}\label{cor:lines}
On the locus $S_r$ of distinct lines the signed pair at $(P,Q)$ is
\[
\begin{array}{c|ccc|c}
 & a=1 &1<a<r &a=r &\text{total}\\ \hline
 S_r & (g(r-\epsilon),g)&(0,0)&(-g,-g)&(g(r-1-\epsilon),0).
\end{array}
\]
\end{corollary}
\begin{proof}
There is only the constant rank word, with stabilizer of order $r$.
Here $M=1$, $W=r-\epsilon$ and $\eta=1$.
\end{proof}

\paragraph{Rank nine.}
For $g=3$ one has $b=72$, $L=24$ and $\dim X_9=168$.
The three terms of \eqref{eq:local} are
\[
 [9]_t T_1(B),\qquad t^{54}(1+t^3+t^6)T_3(B),\qquad
 t^{72}T_9(B).
\]
For $B=S_9$ the last trace is $F(9)-3^6F(3)$.
The following pairs are signed contributions at $(72,95),(73,96)$,
with no division by $g$. Exponents in the first column count distinct
stable bundles of a given rank.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Ranks & $a=1$ & $a=3$ & $a=9$ & Total\\
\midrule
$1^9$ & $(27,3)$ & $(0,0)$ & $(-3,-3)$ & $(24,0)$\\
$3^3$ & $(12,3)$ & $(-3,-3)$ & $(0,0)$ & $(9,0)$\\
$1^3 2^3$ & $(-381,-51)$ & $(3,3)$ & $(0,0)$ & $(-378,-48)$\\
\midrule
All types combined & $(0,0)$ & $(0,0)$ & $(-3,-3)$ & $(-3,-3)$\\
\bottomrule
\end{tabular}
\end{center}
The last row includes the types omitted from the display. The two
nonzero length-three pairs cancel. Indeed all rank counts must be
divisible by three, leaving only the three displayed profiles, and
the constant word of length nine has $N_3=0$.
The zero on $S_9$ at $Q$ comes from cancellation between the
restricted ambient intersection complex and the full cycle.
The theorem fixes three positions. Other powers of $t$ on the same
differences may occur locally.

\paragraph{Ancillary material.}
The accompanying tables list all multiplicity-free types in ranks
nine and fifteen, with separate columns for the genus-two correction.
Further tables give the two outer differences by type in ranks
three, five, nine and fifteen for $2\le g\le4$, and the unshifted traces \eqref{eq:trace} for every
line-bundle multiplicity type in rank nine and genera two and three.
The accompanying programs check the counts by rotations and
recompute the tables from the identities below.

\appendix
\section{Ordered stable factors and the Hall logarithm}\label{sec:ordered}

We prove Theorem~\ref{th:local} using relative classes. The argument
also explains why virtual Tate coefficients suffice in the presence
of permutation monodromy.

\subsection{Ordered spaces and characters}

First allow the determinant to vary. On the ordered configuration of
distinct stable labels $F_i$ of ranks $n_i$, take a multiplicity vector
$\alpha$ and write
\[
 |\alpha|_n=\sum_i n_i\alpha_i=N,\qquad
 p_\alpha(F)=\left[\bigoplus_i F_i^{\oplus\alpha_i}\right].
\]
Zero entries are allowed for intermediate calculations.
Let $\Gamma$ permute indices preserving the pairs $(n_i,\alpha_i)$.
For positive multiplicities, restricting to
$\sum_i\alpha_i\det F_i=0$ gives the ordered space $D_\alpha$.
Its quotient by $\Gamma$ maps bijectively on geometric points to the
type $B$, by uniqueness of the polystable representative. This gives a
piecewise isomorphism over $U_N$. Indeed in characteristic zero a
bijective morphism is an isomorphism on dense opens after separating
irreducible components, and one proceeds on the complements.
The types themselves are locally closed. Direct sum with prescribed
repetitions extends to a finite map from the closed determinant locus
in the product of the projective moduli spaces. The complement of
the distinct stable configurations is closed, and its image misses
the type. Indeed a strictly semistable slot increases the number of
simple factors counted with multiplicity, while a collision among
stable slots reduces the number of distinct factors. The type is thus
a difference of two closed images. These arguments also apply with
varying determinant.

We work in the localized equivariant Grothendieck group of complexes
of mixed Hodge modules. A constant virtual Tate coefficient means
a sum of Tate scalars times finite representations tensored with
the constant class on the ordered base. We use $t$ also for the
Tate scalar in coefficient characters. At a permutation $\tau$ the
character refers to this representation, even when $\tau$ moves the
base point. We will construct such representatives by identities of
relative classes. This makes no assertion that each cohomology sheaf
of a restriction is constant.

A product of frame groups with permuted equal factors has character
a product of $E_c(\GL_m;t^l)$, one per cycle of length $l$ on
such factors. These characters are invertible after Tate localization
since
\[
 E_c(\GL_m;t)=t^{\binom m2}\prod_{j=1}^m(t^j-1).
\]
To see that the inverse exists in the localized rational representation
ring, observe that the polynomial with the distinct character values as roots annihilates
the class, and its constant term is invertible. This justifies
equivariant division by frame classes below.

\subsection{The socle identity}

For $\tau$ on the labels, let $O'$ run over its cycles of lengths
$l_{O'}$. For $\gamma$ invariant under $\tau$ write
$\gamma_{O'}$ for the common entry. Put
\begin{equation}\label{eq:H}
 \mathcal H_\tau(\mathbf z)=
 \sum_{\tau\gamma=\gamma,\ \gamma\ge0}
 t^{-c|\gamma|_n^2/2}\mathbf z^\gamma
 \prod_{O'}\prod_{j=1}^{\gamma_{O'}}(1-t^{l_{O'}j})^{-1}.
\end{equation}
Define the normalized logarithm
$\Lcal_N=(\LL-1)y^{cN^2}(\log\Fcal)_N$, using the rank-$N$ part.

\begin{lemma}\label{lem:socle}
The pullbacks of $\Bcal_N$ and $\Lcal_N$ by $p_\alpha$ have constant
virtual Tate coefficients equivariantly for the label group. In the
case of $\Lcal_N$ a coefficient character is
\begin{equation}\label{eq:log}
 (t-1)t^{cN^2/2}[\mathbf z^\alpha](-\log\mathcal H_\tau).
\end{equation}
\end{lemma}
\begin{proof}
The category of semistable bundles of slope zero is abelian of finite
length, with the stable bundles as simples. For an object $E$ with
the indicated graded factors its socle, the sum of its simple
subobjects, is $\bigoplus_i F_i\otimes\Hom(F_i,E)$.
Write $h_i=\dim\Hom(F_i,E)$. Mark a semisimple subobject with
multiplicities $\beta_i$, including the zero subobject. On strata of
constant $h_i$ with base change, the choices form a product of
Grassmannians $\mathrm{Gr}(\beta_i,h_i)$. Universal stable families
exist étale locally from the stable Quot charts. Changes of basis
preserve the Schubert classes, so the relative cohomology of each
Grassmannian is constant Tate. This computation is insensitive to
the scalar ambiguity in the families.

Weight each marking by the tensor product over labels of
$t^{\binom{\beta_i}2}$ in parity $\beta_i$, with the graded action
on permutations. On a cycle of length $l$ with invariant marking
size $j$, the alternating sign and permutation sign multiply to
$(-1)^{lj+(l-1)j}=(-1)^j$. The variable becomes $z=t^l$.
The total character for a cycle with common Hom dimension $h$ is
\[
 \sum_{j=0}^h(-1)^j z^{\binom j2}\genfrac{[}{]}{0pt}{}{h}{j}_z
 =\prod_{i=0}^{h-1}(1-z^i),
\]
where the Gaussian binomial is the Grassmannian polynomial.
The equality follows by expanding $\prod_{i=0}^{h-1}(1-wz^i)$ and
setting $w=1$. Some $h_i$ is positive whenever $E\ne0$, so the
weighted sum vanishes. To obtain the equivariant identity, stratify
the framed atlas by $(h_i)$, use its stabilizer on each stratum
and induce back. For that stabilizer the calculation is
the character of the constant coefficient on the stratum.

Compute the same marked stack by fixing the subobject $S$ and
quotient $Q'$. All extensions have the required graded object.
Their stack has factor
$t^{-\chi(Q',S)}=t^{c|\beta|_n(N-|\beta|_n)}$.
Indeed on framed charts the relative Hom complex is represented
in degrees zero and one by vector bundles, using a large twist
and restriction to the twisting divisor. The extension stack is
the degree-one bundle modulo the additive action of the degree-zero
bundle by the differential. Stratifying by the rank of the differential
gives the extension space and the automorphism group of the extension.
The vector bundle and vector group factors are the corresponding
Tate powers, with canonical complex orientations under permutations.
Their rank difference is constant by Riemann--Roch.

The semisimple subobject contributes the inverse frame class for
$\prod_i\GL_{\beta_i}$. More explicitly, with a common Quot twist
let $a_i$ be the section dimensions for $F_i$, and
$A=\sum_i a_i\beta_i$. Étale locally the framed semisimple family
has fibre $\GL_A/\prod_i\GL_{\beta_i}$, using section space
$\bigoplus_i\C^{a_i}\otimes\C^{\beta_i}$. The map given by these
frames identifies the family with the semisimple locus piecewise.
Transition matrices of the stable frames belong to the connected
centralizing group $\prod_i\GL_{a_i}$. Their action on cohomology
is trivial and the scalar ambiguities act through the multiplicity
groups. A block permutation acts by translation on the ambient frame
group and permutes the multiplicity groups in the torsor. Dividing
by the ambient frame thus gives the asserted inverse with its label
action. The same torsor calculation on the two ends of the extension
descends the computation from framed charts. In particular no global
splitting of a scalar gerbe is needed.

On a cycle, the marking power cancels the leading Tate power of
$\GL_{\beta_i}$, and the sign changes the remaining denominator to
$\prod_{j=1}^{\beta_i}(1-t^{lj})$. If $B_\gamma(\tau)$ denotes
the coefficient for the stack class, the resulting recurrence for
$N>0$ is
\[
 0=\sum_{\substack{0\le\beta\le\alpha\\ \tau\beta=\beta}}
 t^{c|\beta|_n(N-|\beta|_n)} B_{\alpha-\beta}(\tau)
 \prod_{O'}\prod_{j=1}^{\beta_{O'}}(1-t^{l_{O'}j})^{-1}.
\]
Moving multiplicities give induced summands with zero trace at
$\tau$. The zero marking has coefficient one on the unknown class,
so induction starting at $B_0=1$ proves constancy before taking
characters. Multiplying by $t^{-cN^2/2}$ identifies the series of
normalized stack coefficients with $\mathcal H_\tau^{-1}$.

Finally, on the ordered base a fibre of direct sum is the set of
ways of distributing the multiplicities among the slots. Its reduced
pullback is a disjoint union of the corresponding graphs, by
Jordan--Hölder uniqueness and finiteness. For ordinary convolution
the character counts only groupings with each slot invariant under
$\tau$. Thus ordinary products are exactly multiplication of the
series just obtained. Taking the logarithm gives \eqref{eq:log}.
\end{proof}

\subsection{Permutations of the slots}

For any $N$ equation \eqref{eq:hall} gives the triangular identity
\begin{equation}\label{eq:tri}
 \Lcal_N=\sum_{a\mid N}
 \frac{(-1)^{c(N/a)^2(a-1)}}{a}
 \frac{\LL^{b_{N,a}}}{[a]_\LL}\,\Psi_a\Ical_{N/a}.
\end{equation}
For a class with constant coefficient characters $P_\beta$ on ordered
configurations, the character for its $a$-cycle above $\alpha$ is
\begin{equation}\label{eq:transport}
 \sum_{\substack{\tau^a\beta=\beta\\
 \beta+\tau\beta+\cdots+\tau^{a-1}\beta=\alpha}}
      P_\beta(\tau^a;t^a).
\end{equation}
Indeed a grouping fixed by the simultaneous action of the cycle
and $\tau$ is determined by the multiplicities $\beta$ in the first
slot. The composition around the orbit is $\tau^a$, and the graded
tensor trace makes the indicated substitution. One can use the
inverse cycle throughout.

Here pullback by an invariant map carries the canonical label
linearization. For moving groupings one induces from the stabilizer
of the corresponding graph. The graded tensor calculation on a
fixed orbit applies to virtual coefficient models as well. To see
this, filter a tensor power of a short exact sequence by the number
of quotient factors, retaining all subsets of the slots. This gives
the power operation on classes with the permutation action.
Truncation gives the same identity for complexes, with the Koszul
signs. Equivalently one first forms the external tensor powers of the
complexes on separate slots with their permutation action and then
pulls back to the grouping graphs. Scalar denominators can be
cleared first, since a cycle substitutes $t^a$ in the scalar.
Thus the computations use relative classes throughout, without
inferring monodromy from numerical stalk traces.

The $a=1$ term of \eqref{eq:tri} is $\Ical_N$. Lemma~\ref{lem:socle}
and induction with \eqref{eq:transport} give constant virtual Tate
models also for $p_\alpha^*\Ical_N$ and every cycle on lower inputs.
For a type $B$ the Hodge trace is obtained by multiplying the
coefficient character at $\tau$ by
$Z_\alpha(\tau)=E_{c,\tau}(D_\alpha)$ and averaging over $\Gamma$.
This follows by taking rational invariants on the genuine finite
quotient of the ordered labels. The ordered slots of
\eqref{eq:trace} introduce no extra factorial.

For example, for line labels the trace on the space allowing all
collisions is
\begin{equation}\label{eq:lines}
 (\gcd_i\alpha_i)^{2g}
 \prod_{z=u,v}\left(\frac{\prod_{O'}(1-z^{l_{O'}})}{1-z}\right)^g .
\end{equation}
A unimodular change of coordinates gives the component count for
the weighted sum kernel. The primitive weighted sum labels its
components and is fixed by $\tau$. On the connected kernel one
removes one invariant direction, and translations have trivial
cohomological action. Subtracting the traces for all invariant
nondiscrete equality partitions, with weights summed in each block,
recursively gives $Z_\alpha$. This calculation underlies the
ancillary line tables.

\section{The two largest differences on stable configurations}\label{sec:stable}

\subsection{Removing collisions and imposing the determinant}

Write $V_n=E_c(U_n^{\rm s})$ for the stable open with varying
determinant. For ordered distinct stable labels of ranks $k_i$ and
positive weights $w_i$, denote the configuration trace at a permutation
$\pi$ preserving ranks and weights by $Z_{\mathbf k,\mathbf w}(\pi)$
when $\sum_i w_i\det F_i=0$, and by $Z^{\rm var}_{\mathbf k}(\pi)$
without that condition. Put $A=E_c(J)=(1-u)^g(1-v)^g$.

\begin{lemma}\label{lem:config}
With $n=\sum_i k_i$ one has
\begin{align}
 \gap Z_{\mathbf k,\mathbf w}(\pi)&\le g(n-1),&
 \gap Z^{\rm var}_{\mathbf k}(\pi)&\le gn .\label{eq:config}\\
 \intertext{For weights one, writing $l_O$ for cycle lengths, one has}
 \gap\left(\prod_{O} V_{k_i}(u^{l_O},v^{l_O})
             - A Z_{\mathbf k,\ind}(\pi)\right)&\le gn-2,
 & &i\in O . \label{eq:comparison}
\end{align}
\end{lemma}

\begin{proof}
First allow all semistable slots and use the restriction of the external
product of their normalized intersection complexes. With $s$ slots,
the closed determinant locus has a finite étale cover
\[
 \ker\left(\sum_i w_i k_i:J^s\to J\right)\times\prod_i M_{k_i},
 \qquad (T_i,E_i)_i\longmapsto (E_i\otimes T_i)_i .
\]
This is the pullback by the product of the maps $[k_i]$ on
the determinants. The kernel is a disjoint union of translates of
$J^{s-1}$. On the cover the coefficients are the constant complex on
the kernel times the normalized intersection complexes on the fixed
fibres. The analogous cover for varying determinant has $J^s$ in
place of the kernel. The projective Hodge structures on these covers
give the bounds in \eqref{eq:config} for the closed spaces by
Lemmas~\ref{lem:bound} and \ref{lem:two}. The bounds improve by two
if any $k_i\ge2$. Taking invariants of the finite deck group and
then a permutation trace cannot enlarge Hodge support. This argument
uses purity on the projective factors, so the gaps of the $I_{k_i}$
bound actual Hodge summands there. If all $k_i=1$ and $w_i=1$,
the varying trace is exactly $A$ times the fixed one by
\eqref{eq:lines}. We thus have the comparison of the two closed
traces through the top two differences in every case of unit weights.

To pass to open configurations, decompose all slots simultaneously
by distinct stable factors of ranks $n_j$ and multiplicities $b_{ij}$
in slot $i$. Each column is used and $\sum_j b_{ij}n_j=k_i$.
The new determinant weights are $\alpha_j=\sum_i w_i b_{ij}$.
Take matrices up to permutations of columns with the ranks attached.
A moved orbit of types has trace zero by equivariant additivity.
On an invariant type take all lifts to column permutations $\tau$
with $b_{\pi i,\tau j}=b_{ij}$ preserving the ranks. They form a
coset of the group of identical columns with equal rank. The
contribution is the average over this coset of
\begin{equation}\label{eq:matrix}
 Z_{\mathbf n,\alpha}(\tau)
 \prod_{O} P_{b_{i,*}}(\tau^{l_O};t^{l_O}),\qquad i\in O ,
\end{equation}
where $P_\beta$ is the coefficient character for the restricted
$\Ical$ in Appendix~\ref{sec:ordered}. Indeed the projector onto the
column group invariants composed with one lift gives this average.
The product follows by composing around the slot cycles. The varying
trace uses the same product with $Z^{\rm var}$. Zero columns of
an individual row may be ignored in its coefficient.

The type of distinct stable slots contributes the desired configuration
trace with coefficient one. For every other type,
\[
 \sum_j n_j^2\le \sum_{i,j} b_{ij}n_j^2\le\sum_i k_i^2
\]
with at least one strict inequality. Equality throughout requires
one factor per slot, used just once in the tuple. Subtracting
\eqref{eq:matrix} therefore proves \eqref{eq:config} by induction
on $\sum_i k_i^2$, since $\sum_j n_j\le n$ and the coefficients are
Tate. In particular any repeated label gives $\sum_j n_j\le n-1$.
For the comparison with unit weights, all such repeats have gap
at most $g(n-1)\le gn-2$ after multiplying the fixed trace by $A$,
and likewise on the varying side. The remaining proper matrices
have new weights one, so the same induction compares the two open
traces. Finally restoring collisions of stable slots on the varying
side loses at least $g$ in the gap bound on the added loci.
The graded trace on the product of the stable opens is the product
in \eqref{eq:comparison}.
\end{proof}

For a repeated summand in rank $r$ one has $\sum_i n_i\le r-1$.
Applying \eqref{eq:config} to the projector of
Appendix~\ref{sec:ordered} gives $\gap E_{r,a}(B)\le L-g$ for every
$a$. This proves the first assertion of Theorem~\ref{th:local}.

\subsection{The first two powers of the logarithm}

We now use $x=t^{-1}$ and take coefficients at $x=0$.
For a multiplicity-free list of $\ell$ ranks $n_i$ of sum $n$ put
\[
 B_* = c\sum_{i<j}n_i n_j,\qquad
 D_*=B_*-\ell+1,\qquad D_n=b_n-n+1 .
\]
Then $D_n=D_*+\sum_i D_{n_i}$. Denote the character of the
restricted $\Lcal_n$, divided by $t^{D_*}$, by $G_\tau(x)$.
If $\tau$ has $h'$ cycles $O$ of lengths $l_O$ and rank sums
$s_O=\sum_{i\in O}n_i$, then \eqref{eq:log} gives
\begin{equation}\label{eq:part}
 G_\tau(x)=\frac{1-x}{\prod_O(1-x^{l_O})}
 \sum_{\mathcal P}(-1)^{h'+|\mathcal P|}(|\mathcal P|-1)!
 x^{\frac c2\left(\sum_{B'\in\mathcal P}
 (\sum_{O\in B'}s_O)^2-\sum_i n_i^2\right)} .
\end{equation}
Here $\mathcal P$ ranges over set partitions of the cycles.
Indeed, for the coefficient of $z_1\cdots z_\ell$ in the logarithm,
an invariant subset is a union of cycles. Ordering the blocks and
dividing by their number gives the factorial, and the cycle
denominators contribute the sign $(-1)^{h'}$ upon replacing $t$
by $1/x$. The exponent is $c$ times the sum of the pairwise rank
products within the blocks. In particular $G_\tau$ is regular at zero.

Let $T(\tau)=(\ell-1)!\ind_{\tau=1}$. Then
\begin{equation}\label{eq:G}
 G_\tau=T(\tau)+x(R(\tau)-T(\tau))+O(x^2),
\end{equation}
where
\[
 R(\tau)=
 \begin{cases}
 \ell!-\epsilon\binom{m_1}{2}(\ell-2)! &\tau=1,\\
 \epsilon(\ell-2)! &\tau\text{ interchanges two lines and fixes all else},\\
 0 &\text{otherwise}.
 \end{cases}
\]
Terms involving a pair are omitted for $\ell=1$.
Indeed, divide \eqref{eq:part} by $1-x$. At exponent zero we must
have singleton labels, so $\tau=1$. The denominator then contributes
$\ell(\ell-1)!$ at order one. Exponent one in the sum requires $c=1$
and a single pair of lines. They can be two fixed points merged into
a block, with a minus sign, or a transposition, with a plus sign.

\subsection{The varying stable locus}

For the two highest possible differences put
\[
 C_n(x)=t^{-D_n}V_n\langle gn\rangle,\qquad
 J_n(x)=\frac{t^{-D_n-1}}{-g}V_n\langle gn-1\rangle,\qquad
 s_0=(-1)^c .
\]
\begin{lemma}\label{lem:stable}
These functions are regular at zero and
\begin{align*}
 C_n(x)&=-s_0^n+O(x^2),\\
 J_n(x)&=-s_0^n\big(1+(1+\ind_{n\ge2}-\epsilon\ind_{n=2})x\big)
          +O(x^2).
\end{align*}
\end{lemma}
\begin{proof}
Use the same two normalizations on the varying-determinant realization
of $\Lcal_n$. In \eqref{eq:tri} all terms with $n/a\ge2$ miss
both differences. Indeed the cover by $J\times M_{n/a}$ bounds
the gap of the varying intersection polynomial by $g(n/a)-2$,
and the absolute cyclic trace multiplies gaps by $a$.
Only the term
\[
 \frac{(-1)^{c(n-1)}}n\frac{t^{b_n}}{[n]_t}A(u^n,v^n)
\]
remains. Its normalized coefficients are
$-s_0^n(1-x)/(n(1-x^n))$ and $-s_0\ind_{n=1}(1+x)$.
The parity sign in \eqref{eq:tri} matters here, since intermediate
ranks need not be odd.

Alternatively stratify the logarithm by types. By Lemma~\ref{lem:config}
repeated factors and collisions can be discarded at these two
differences. For each multiplicity-free rank list average $G_\tau$
over $\prod_j\mathfrak S_{m_j}$ with a factor $C_j(x^{l_O})$ for
each cycle on rank $j$. For the second difference one marks one
fixed label, replacing its factor by $J_j(x)$, and sums over the
marks. Only a fixed label can lose one in the difference.
The powers of $t$ match by the identity for $D_n$ above.
The single stable slot has coefficient one, so these equations
prove regularity by induction on $n$.

For details of the averages use a rank variable $z$ and set $y_0=s_0z$.
Write the two series $\sum_{n\ge1}C_n(x)z^n$ and
$\sum_{n\ge1}J_n(x)z^n$ as $C_0+xC'_0+O(x^2)$ and
$J_0+xJ'_0+O(x^2)$, respectively. The subscript zero here denotes
constant order in $x$, and primes denote linear coefficients.
Put $U=(1-C_0)^{-1}$. At order zero only the identity in
\eqref{eq:G} contributes. Dividing $(\ell-1)!$ by $\prod m_j!$
counts ordered lists with weight $1/\ell$. Marking cancels this
denominator. Thus
\[
 -\log(1-C_0)=\log(1-y_0),\qquad J_0 U=-y_0,
 \qquad C_0=J_0=-\frac{y_0}{1-y_0}.
\]
At linear order the corresponding equations are
\begin{align*}
 C'_0 U+C_0 U+\log(1-C_0)&=-\log(1-y_0)-y_0,\\
 J'_0 U+J_0 C'_0 U^2+J_0 U^2-J_0 U-\epsilon z^2 U&=-y_0 .
\end{align*}
Indeed varying one input in the constant-order sums gives the primed
terms. The $\ell!$ in $R$ counts ordered lists, giving $C_0 U$ and
$J_0 U^2$. Subtracting $T$ subtracts the constant-order sums.
When $g=2$ the two pair terms of $R$ cancel without a mark or
with a mark outside the pair, since $C_1(0)=1$. A mark on the pair
is possible only for the identity. Its two choices cancel the
factor $2!$ in the pair count, leaving $-z^2 U$ since $J_1(0)=1$.
The right sides are the linear coefficients of the global formula
above. Solving gives $C'_0=0$ and
$J'_0=-y_0(1+y_0)/(1-y_0)+\epsilon z^2$, as claimed.
\end{proof}

\section{Averaging and proof of the local formula}\label{sec:average}

Return to odd $r$ and a multiplicity-free type $\lambda$.
For $a,d\mid r$ form the relative classes
\[
 \Rcal_a=\LL^{b_{r,a}}[r/a]_{\LL^a}\Psi_a\Ical_{r/a},
 \qquad
 \Dcal_d=\LL^{b_{r,d}}[r/d]_{\LL^d}\Psi_d\Lcal_{r/d}.
\]
By Proposition~\ref{prop:local}, $\mathcal C_B(\Rcal_a)=E_{r,a}(B)$.
All signs in \eqref{eq:tri} are positive at divisors of $r$.
Using $b_{r,d}+d b_{r/d,a/d}=b_{r,a}$ gives
\begin{equation}\label{eq:mob}
 \Dcal_d=\sum_{d\mid a\mid r}\frac da\Rcal_a,\qquad
 \Rcal_a=\sum_{a\mid d\mid r}\mu(d/a)\frac ad\Dcal_d .
\end{equation}

Divide both coefficient characters by $t^{D_*+r-1}$.
For $\Dcal_d$, a grouping in \eqref{eq:transport} exists exactly
when $d$ divides every cycle length of $\tau$. Indeed each label
occurs once, so on each cycle the first slot selects one residue
class modulo $d$. This gives $d^{h'}$ choices. Let $\tau/d$ have
the same cycles shortened by $d$ with their label ranks retained.
If $D_*'$ is the quantity $D_*$ in the first slot, then
$b_{r,d}+dD_*'=D_*+d-1$ by the rank sum formula.
Consequently the normalized character is
\[
 d^{h'}[r/d]_{x^d} G_{\tau/d}(x^d)
\]
when the grouping exists, and zero otherwise. Its constant term
requires all cycles to have length $d$. With $h'=\ell/d$ the value
is $d^{h'}(h'-1)!$. Dividing by the centralizer order
$d^{h'}\prod_j(m_j/d)!$ in the label group gives the average
\[
 \frac d\ell\frac{(\ell/d)!}{\prod_j(m_j/d)!}
\]
if $d\mid h$, and zero otherwise. By \eqref{eq:mob} the constant
term for $\Rcal_a$ therefore averages to $N_a$.
Only $d=1$ can contribute a linear term. Since $r>1$,
$[r]_x G_\tau(x)=T(\tau)+xR(\tau)+O(x^2)$.
The average of $R$ is $M$, as the two pair terms cancel after
counting the $\binom{m_1}{2}$ transpositions.

Let $P_a(x)$ be the average of the normalized character of
$\Rcal_a$ multiplied by the stable factors $C_j(x^{l_O})$ over
all cycles. Write $Q_a(x)$ for the average with one fixed label
marked as in Lemma~\ref{lem:stable}. These are the two varying
coefficients normalized by $t^b$ and $-g t^{b+1}$, respectively,
since $D_*+r-1+\sum_iD_{n_i}=b$.
At constant order the contributing cycle lengths are odd, so
the product of stable leading factors is $S=(-1)^\ell s_0^r$.
It has the same value at the exceptional transposition when $g=2$,
because a rank-one leading factor is then one. Thus
\begin{equation}\label{eq:PQ}
 \frac{P_a}{S}=N_a+x\ind_{a=1}M+O(x^2),\qquad
 \frac{Q_a}{S}=\ind_{a=1}\big(M+x(W+M)\big)+O(x^2).
\end{equation}
For the marked constant term only the identity permutation survives,
and marking any of the $\ell$ labels gives $M$ after averaging.
At order one the term $\ell!\ind_{\tau=1}$ gives $\ell M$
with a mark.
The transposition loses two choices of mark, leaving the correction
$-\epsilon M_{11}$, since $M_{11}=M m_1(m_1-1)/(\ell(\ell-1))$
for $\ell>1$. The remaining term, from the marked $J_j$ in
Lemma~\ref{lem:stable}, is
$M+M_{>1}-\epsilon M_{(2)}$, by counting the possible first
letter. This proves \eqref{eq:PQ}.

Finally \eqref{eq:comparison} permits division at the two highest
differences by
\[
 A(t/v,v)=(-1)^g v^g\left(1-g(1+t)v^{-1}+O(v^{-2})\right).
\]
The normalized coefficient characters are Tate, so the error in
that comparison stays below both differences. The resulting signed
coefficients of $E_{r,a}(B)$ on differences $L$ and $L-1$ are
respectively
\[
 (-1)^g t^b P_a,\qquad
 g(-1)^g t^{b+1}\big(Q_a-(1+x)P_a\big).
\]
Here $L$ is even. Since $(-1)^g S=\eta$, extracting the indicated
powers of $t$ gives \eqref{eq:types}. In particular the $xP_a$
term affects $P$ but not $Q$. The traces are symmetric in $u,v$
by conjugation of Hodge types and conjugacy of a cycle with its
inverse in the slot group. This completes the proof of
Theorem~\ref{th:local}.\hfill$\square$

\paragraph{Computing the complete differences.}
For the ancillary tables one can retain the power series instead
of stopping after the linear coefficient. At each rank $n$ subtract
the proper multiplicity-free lists, using \eqref{eq:part} with the
unmarked and marked products in Lemma~\ref{lem:stable}, from the two
global logarithm coefficients in that proof. The remaining terms
are $C_n$ and $J_n$. Equations~\eqref{eq:mob} and
\eqref{eq:comparison} then give the two signed polynomials by the
same averages $P_a,Q_a$ above. All normalized series are regular
at zero. Keeping powers through $x^{b+1}$ suffices, since larger
powers give negative exponents of $t$ on both differences.

\section{The sharp intersection cohomology bound in even genus}\label{sec:sharp}

Throughout Appendices D and E, $g$ is even. The statements about
$I_k$ in this appendix hold for every $k\ge2$, and those about the
product in \eqref{eq:even} use $r=2h$. The comparison in Appendix E
starts at $r=2h\ge4$. Put $s=L_k-j$ (the loss) and
\[
 P_k(t,z)=t^{-b_k}z^{L_k}I_k(-tz,-1/z).
\]
Its $z^s t^i$ coefficient is $\dim\IH^{b_k+i,b_k+i+j}(M_k)$.

\begin{lemma}\label{lem:sharp}
For $k\ge2$ the largest difference of $I_k$ is $L_k-k$. On every
difference $0\le j\le L_k-k$ the first exponent $p$ is $\mu(j)$,
with multiplicity $\binom g{j\bmod g}$. In \eqref{eq:even} the
identity term fills \eqref{eq:interval} on every such row for $k=r$.
Every other term is supported strictly between the endpoints.
\end{lemma}

\begin{proof}
\emph{The rank series.}
Use the varying-determinant realization of \eqref{eq:hall}, substituting
$u=tz$, $v=1/z$ and multiplying rank $k$ by $(-t^{c/2}z^g X)^k$.
Denote the resulting series on the left, before taking its logarithm,
by $F$. Then
\begin{equation}\label{eq:logF}
 \log F=\sum_{k,m\ge1}\frac{X^{km} W_k(t^m,z^m)}{m(t^m-1)},\qquad
 W_k=(-1)^k(1-z)^g(1-tz)^g P_k(t,-z).
\end{equation}
Indeed $ck^2(m-1)+km\equiv k\pmod2$. The finite \'etale cover
$J\times M_k\to U_k$ by tensor product gives
$E_c(U_k,\IC^0_{U_k})=E(J)I_k$. Its deck group $J[k]$ acts by
translations on $J$ and trivially on $\IH^*(M_k)$ by
\cite[Theorem~0.4]{MS}. This use of the cover is global.

Set $x_i=t^i$, $T=\operatorname{diag}(x_i)$, $d_i=\prod_{j=1}^i(1-t^j)$,
$d_0=1$. Use matrices indexed by positive integers, truncated at $N$
modulo $X^{N+1}$. Put $C_{ij}=(1-x_i x_j)^{-1}$. For diagonal $Q$ set
\[
 Q_i=\frac{(-1)^{i+1}X^i t^{\binom i2}}{d_{i-1}d_i}
       \prod_{j=1-i}^{i}(1-zt^j)^g,\quad
 R=(1-QC)^{-1}Q,\quad \Dcal=\det(1-QC).
\]
By \cite[Theorem~5.11]{MR}, each nonempty ordered composition contributes
one $Q_i$ per part and $C_{ij}$ per adjacent pair. Indeed the
fractional parts vanish in degree zero. The residue of the $i$ curve
zeta factors gives denominator $-d_{i-1}d_i$, and factoring
$(-t^j/z)^g$ from $(1-t^j/z)^g$ for $0\le j<i$ leaves the displayed
powers after the rank substitution. With $\ind$ the column of ones,
$C-\ind\ind^t=TCT$, so the determinant lemma gives
\begin{equation}\label{eq:detF}
 F=1+\ind^t R\ind=\Dcal(t^2X;t,z)/\Dcal(X;t,z).
\end{equation}

\emph{The missing losses.}
Let $H_{ab}=\sum_{i,j} x_i^{-a} R_{ij} x_j^b$.
We first prove $\deg_X H_{ab}\le a+b$ at $z=0$ for $a\ge1$, $b\ge0$.
At $z=0$ one has
\[
 G_n(Y):=[X^n]\sum_i Y^i(R\ind)_i
   =\frac{Y\prod_{j=1}^{n-1}(1-t^jY)}{d_n d_{n-1}}\qquad(n\ge1).
\]
To verify this by induction use $R\ind=Q(\ind+CR\ind)$.
The proposed expression gives the $i$th row of the multiplication by $C$ as
\[
 \sum_{l\ge0} t^{il}G_n(t^l)
 =\frac1{d_n}\sum_{l\ge0} t^{(i+1)l}\frac{d_{l+n-1}}{d_l d_{n-1}}
 =\frac{d_i}{d_n d_{i+n}} .
\]
The last equality expands $\prod_{j=0}^{n-1}(1-t^j x)^{-1}$ at
$x=t^{i+1}$. With constant input $1$ at $n=0$ the recurrence thus gives
$[Y^i]G_N=(-1)^{i+1}t^{\binom i2}/(d_{i-1}d_{N-i}d_N)$ for $1\le i\le N$,
the finite binomial expansion above. Both product expansions follow
by induction on their length.

Now $G_n(t^{-a})=0$ for $n>a$, proving the bound for $b=0$.
The rank-one inverse identity
$R(t^2X)=T(R-R\ind\ind^t R/F)T$ gives
$H_{1,b-1}(t^2X)=H_{0b}(X)/F$ and hence, for $b\ge1$,
\[
 H_{ab}(X)=H_{a+1,b-1}(t^2X)+H_{a0}(X)H_{1,b-1}(t^2X).
\]
Induction on $b$ proves the bound. To restore $z$, write
$\lambda_m=gt^m/(1-t^m)$, so
$z\partial_z Q=\sum_{m\ge1}\lambda_m z^m(T^m-T^{-m})Q$.
Differentiating yields
\begin{align*}
 z\partial_z\log\Dcal
 &=\sum_{m\ge1}\lambda_m z^m\sum_{l=0}^{m-1} H_{m-l,l},\\
 z\partial_z H_{ab}
 &=\sum_{m\ge1}\lambda_m z^m\Big(
 H_{a,b+m}-H_{a+m,b}-\sum_{l=0}^{m-1} H_{a,l}H_{m-l,b}\Big).
\end{align*}
Indeed $(T^mC-CT^{-m})_{ij}=-\sum_{l=0}^{m-1}x_i^l x_j^{l-m}$.
Use this in the logarithmic trace with $R$ symmetric, and in
$RT^m-T^{-m}R+R(T^mC-CT^{-m})R$ for the variation of $R$.
Induction gives $\deg_X[z^s]H_{ab}\le a+b+s$, hence
$\deg_X[z^s]\log F\le s$ for $s>0$ by \eqref{eq:detF}.

At $z=0$, $G_n(1)=1/d_n$ gives $F(tX)=(1-X)F(X)$, so
$\log F=\sum_{m\ge1}X^m/(m(1-t^m))$ there. This is exactly the
$k=1$ contribution in \eqref{eq:logF}. No negative losses occur
by Lemma~\ref{lem:bound}. Inducting in rank in \eqref{eq:logF}
now excludes $0\le s<k$ for $k\ge2$. Indeed an order $m>1$ at
positive loss requires $m\mid s$ and loss $s/m<k/m$ in the lower rank.

\emph{The first exponent.} With $\mu_{\rm ar}$ the arithmetic M\"obius
function, inversion of \eqref{eq:logF} and \eqref{eq:detF} gives
\begin{equation}\label{eq:Pinv}
 P_k=\frac{(-1)^k(1-t)(1-t^{2k})}{(1+z)^g(1+tz)^g}
 \sum_{m\mid k}\frac{\mu_{\rm ar}(m)}m
 [X^{k/m}]\log\Dcal(X;t^m,(-z)^m).
\end{equation}
Expand $\log\Dcal=-\sum_{d\ge1}\operatorname{tr}((QC)^d)/d$.
For an ordered list of parts $\lambda=(k_i)$ of sum $k$, let $R_\lambda(s)$
sum the $s$ largest numbers among $g$ copies of each list
$k_i-1,\ldots,1$, padded with zeros. The least possible $t$-exponent
at loss $s$ is bounded below by
\[
 u_\lambda(s)=\sum_i\binom{k_i}2-R_\lambda(s).
\]
Only negative powers from the letters $zt^w$ in $Q$ lower the exponent.
For order $m$ repeat each part $m$ times, since both cost and loss are
scaled by $m$. All other factors expand in nonnegative powers of $t$.

For $k\le s\le L_k$, the one-part bound is
$u_{(k)}(s)=\binom k2-(k-1)s+\tau(s)$, where
$\tau(s)=\sum_{i=0}^{s-1}\lfloor i/g\rfloor$. To compare any two
partitions $\nu,\lambda$, let $d_i'$ be the $i$th reduction of $\nu$
minus that of $\lambda$, sorted decreasingly \emph{before} repetition
by $g$ and padded by zeros. Then
\begin{equation}\label{eq:split}
 u_\lambda(s)-u_\nu(s)=
 \sum_{i=1}^s d'_{\lceil i/g\rceil}-\sum_{i\ge1}d'_i .
\end{equation}
For $\nu=(k)$ and any split $\lambda$, the differences decrease weakly
to zero by position $k$, since the reductions of $\lambda$ drop by
at most one per step. As $\lceil(i+1)/g\rceil\le i$ for $i\ge1$,
the right side is at least $d'_1>0$.

Thus only the single block contributes at $u_{(k)}(s)$. Its factors of
cost zero and one cancel the Jacobian denominator, and its $s$
cheapest letters give $\binom g{s\bmod g}=\binom g{j\bmod g}$.
Adding $b_k$ gives $\mu(j)$ by deleting the $s$ largest costs from
the list in Lemma~\ref{lem:bound}. Hard Lefschetz and duality on
projective intersection cohomology give positivity up to the reflected
endpoint, also after multiplication by $[h]_t$ for $k=r$.

Finally in the normalized product $t^{-b}z^L\Est(Y_r;-tz,-1/z)$,
a divisor $a>1$ uses $P_k(t^a,(-1)^{a+1}z^a)$ and factors of
nonnegative $t,z$ degrees. Its lower bound is therefore at least
$u_{(k,\ldots,k)}(s)$ with $a$ copies. Each summand is symmetric under
$(p,q)\mapsto(D-q,D-p)$ by duality and palindromicity in
\eqref{eq:even}. This proves strict separation at both ends.
\end{proof}

\section{One comparison on each difference}\label{sec:low}

\subsection{The common Hall coefficient}
Fix $r=2h\ge4$, $r\le s=L-j\le L$ and $i=p-b$. Write
$A_k=[k/2]_tP_k$ for even $k$. Since $L=aL_{r/a}+g(a-1)$, reversing
the second bracket in \eqref{eq:even} gives
\begin{equation}\label{eq:signed}
 t^{-b}z^L\Est(Y_r;-tz,-1/z)
 =\sum_{a\mid h}([a]_{-z}[a]_{-tz})^g
    A_{r/a}(t^a,(-1)^{a+1}z^a).
\end{equation}
At $z^st^i$ this is $\hst^{p,p+j}$. An inner loss $l$ and bracket
degrees $x,y$ give $s=al+x+y$, $i=av+y$ for inner exponent $v$.
Thus the sign is $(-1)^{s+l}$. Each summand is symmetric about
$i=(s-h)/2$ by interchanging $x,y$ and reflecting $v$ about
$(l-h/a)/2$. The identity term $A_r$ counts intersection cohomology
of $Y_r$, so its coefficients increase weakly up to the middle.

Let $M=M(g,s)=R_{(r-2,2)}(s)$ sum the first $s$ reductions in
$g$ copies of $(r-3,\ldots,1,1)$, padded by zeros. Set
\[
 e=\binom{r-2}2-M,\qquad N_V=\prod_{w\in V}(1+zt^w)^g,\qquad
 H=\frac{1-t^h}{d_{r-1}d_r},\qquad K=(1+t^r)[r-1]_t H .
\]
The two counts $f=f_r(g,s)$ and $T=T_r(g,s)$ are
\begin{equation}\label{eq:counts}
\begin{aligned}
 f&=[z^st^e]t^{\binom r2}H N_V,&V&=(1-r,\ldots,-1,2,\ldots,r),\\
 T&=[z^st^e]t^{\binom{r-1}2}K N_W,&W&=(2-r,\ldots,r-1).
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:position}
All nonzero corrections ($a>1$) start strictly after $e$, and
\begin{equation}\label{eq:at-e}
 [z^st^e]A_r=f-T+\ind_{s\le(r-3)g}\binom g{s\bmod g}.
\end{equation}
For positivity on the interval it suffices that, at each position,
the sum of the magnitudes of the negative contributions be less than $f-T$.
\end{lemma}
\begin{proof}
In \eqref{eq:Pinv} multiplied by $[h]_t$, the single part and the
two rotations of $(r-1,1)$ give $f$ and $-T$ at order one. The
rotations cancel $1/2$ and the two cyclic edges give $(1-t^r)^{-2}$.
The distance from the least cost in the first product to $e$ is
\[
 \Delta=e-u_{(r)}(s)=s+\min(s,(r-3)g)-(2r-3)
\]
by subtracting the reduction lists.

As in Appendix~\ref{sec:sharp}, repeat parts by the Adams order and
again by $a$ in \eqref{eq:signed}. The bracket factors have nonnegative
cost and loss, so the same lower bounds apply. The partition $\nu=(r-2,2)$ has
bound $e+1$. If $\lambda_1\le r-3$, then $d'_1\ge\cdots\ge d'_{r-3}\ge0$
in \eqref{eq:split}, with $d'_1\ge1\ge d'_{r-2}\ge0$ and later entries
zero. Indeed three or more parts give at most $r-3$ reductions,
and two parts give two final ones. Thus the first $r-2$ terms of
the first sum already cover the second. This includes every repeated
list except $\nu$ itself. The only remaining partition $(r-2,1,1)$
lacks the last one of $\nu$, giving equality at $e$ precisely for
$s\le(r-3)g$. There the cheapest negative letters of its large part
give the displayed binomial with positive sign, the three rotations
cancelling $1/3$. The last assertion follows by reflection and hard
Lefschetz on $A_r$.
\end{proof}

\subsection{One correction for prime half-rank}
For the prime cases, matching labelled $W$-subsets to $V$-subsets
(Supplement~S1) gives
\begin{equation}\label{eq:match}
 f-T\ge
 \begin{cases}
 f/5 & r\ge10,\\
 f/3 & r=4,6,\quad g,s\ge16 .
 \end{cases}
\end{equation}

\paragraph{The rank-two rows.}
Put $C_i=\binom gi$. For $2\le l\le g$ let $B_l(x)=\sum_i C_i C_{l-i}x^i$.
The proof of Lemma~\ref{lem:two} gives for $g\ge4$
\[
 [z^l]P_2=\frac{t^{1-l}}{(1-t)(1-t^2)}
 \left(B_l(t^3)-t^{l-1}B_l(t)
 \begin{cases}t&l\text{ even},\\1-t+t^2&l\text{ odd}.\end{cases}\right)
\]
In particular, including genus two by $M_2\simeq\PP^3$,
\begin{equation}\label{eq:two-row}
 [z^2]P_2=C_2 t^{-1}[4]_t .
\end{equation}
Every entry is bounded by \emph{both} $l\binom{2g}l$ and
$\frac18l(l-1)\binom{2g}l$. Indeed the subtracted series is nonnegative
since $(1-t+t^2)/(1-t)=1+t^2/(1-t)$. Up to the middle $(l-1)/2$,
only $i\le(l-1)/2$ in $B_l(t^3)$ contribute, at most half the mass.
Division contributes at most $1+\lfloor3(l-1)/4\rfloor\le l$,
giving both bounds for $l\ge4$ (use $3$ at $l=4$).
For $l=2$ use \eqref{eq:two-row}. For $l=3$ the maximum is the
middle coefficient by hard Lefschetz, equal to $2C_3$ by expansion.
Use reflection and, for $l>g$, transposition
$[z^l]P_2=t^{l-g}[z^{2g-l}]P_2$. Only $2\le l\le2g-2$ occur.

\paragraph{Application.}
Theorem~\ref{th:even} settles $s=r$. For a prime $h\ge5$ write $k=s-r>0$.
For fixed bracket degrees at most one inner exponent contributes.
Marking two of the $l$ choices in $l(l-1)\binom{2g}l/8$ and removing
$x^{2h}$ gives
\[
 \frac{2g(2g-1)}8[x^k][h]_x^{2g}(1+x^h)^{2g-2}
 \le \frac{2g(2g-1)}8\binom{k+2g-1}k
\]
as a bound per position, since $[h]_x(1+x^h)=[r]_x\preceq(1-x)^{-1}$
coefficientwise.
Supplement~S2 compares $f/5$ with this bound through $(r-3)g$ and
with the rank-two correction directly on the last $2g$ rows.

For ranks four and six the magnitude of the correction at any
position is at most
\begin{equation}\label{eq:common}
 B_r=\sum_{l=2}^{\lfloor s/h\rfloor} b_l[x^{s-hl}][h]_x^{2g},
 \qquad b_l=l\binom{2g}l ,
\end{equation}
using the exact maxima instead for $r=4$, $g=2,4$.
Supplement~S3 proves $f-T>B_r$ by a block estimate for $g,s\ge16$
and by direct coefficients and polynomial differences elsewhere.
These finite inequalities and those of S2 enter the prime cases.
Lemmas~\ref{lem:position} and \ref{lem:sharp} now give the assertion
for all prime $h$.

\subsection{Two corrections in rank eight}
Fix $r=8$ and write $\mathcal I_s(i)=[z^st^i]A_8$. In \eqref{eq:signed} let $N_s(i)$
sum the magnitudes of the negative contributions from $a=2,4$
\emph{before} cancellation, and let $C_s(i)$ sum the magnitudes of
all contributions from these two orders. Thus $C_s$ detects
positions where nonzero contributions cancel.

\begin{lemma}[Rank-eight comparison]\label{lem:eight}
For $9\le s\le7g$ there is an integer $\lambda_s$ such that
\[
 C_s(i)>0\ \Longrightarrow\ i>\lambda_s,\qquad
 \mathcal I_s(\lambda_s)>\max_{i\in\Z} N_s(i).
\]
\end{lemma}
\begin{proof}
We give the estimates in Supplement~S4--S10. Each row of
$(1+t)P_4$ has equal coefficient sums modulo eight, and each row of
$P_2$ has equal sums modulo four (S5). This bounds the contributions
of both orders without using the stringy formula for $Y_4$.

In genus two take $\lambda_s=e$ of Lemma~\ref{lem:position} (S10).
For $g\ge4$ let $M'$ sum the largest $s$ entries of $g$ copies of
$(4,3,2,2,1,1)$ padded with zeros. Take
\[
 \lambda_s=9-M'+\ind_{s\le15}\min(2,\max(s-3g,0)).
\]
This position still precedes the corrections, but the Hall terms
$(7,1)$ and $(6,2)$ can now both occur. Matching the same labelled
slots against $(8)$ controls both subtractions (S6).
Averaging over subsets of these slots gives the strict comparison in
S7--S9, with a separate subtraction of four for the exceptional
choices at $(g,s)=(4,9)$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:all-even}]
Only rank eight with $s>8$ remains, by Theorem~\ref{th:even}.
If $C_s(i)>0$, the same holds at $s-4-i$ by the reflection in
\eqref{eq:signed}. Both indices exceed $\lambda_s$, so hard Lefschetz
and duality for the identity term give
\[
 \hst^{p,p+j}(Y_8)\ge\mathcal I_s(i)-N_s(i)
 \ge\mathcal I_s(\lambda_s)-N_s(i)>0 .
\]
If $C_s(i)=0$, the entry equals $\mathcal I_s(i)$, including gaps
between corrections. Lemma~\ref{lem:sharp} supplies the full interval,
both unchanged endpoints and all exterior zeros.
\end{proof}

\paragraph{Disclosure of AI use.}
OpenAI Codex was used to draft and revise the article and supplement,
develop and check the coefficient arguments, and write and run the
exact arithmetic programs.
Google Gemini was used for an independent review of the manuscript.

\clearpage
\pdfbookmark[1]{References}{bibliography}


\begin{thebibliography}{99}
\small
\raggedright
\bibitem{Bat}
V.~V.~Batyrev, \emph{Stringy Hodge numbers of varieties with Gorenstein
canonical singularities}, in \emph{Integrable Systems and Algebraic Geometry},
World Scientific, 1998, 1--32. \arxiv{alg-geom/9711008}.
\bibitem{EK}
R.~Earl and F.~Kirwan, \emph{The Hodge numbers of the moduli spaces of
vector bundles over a Riemann surface}, Quart. J. Math. \textbf{51}
(2000), 465--483. \doi{10.1093/qjmath/51.4.465}. Numbering as in
\arxiv{math/0012260}.
\bibitem{FST}
C.~Felisetti, A.~Szenes and O.~Trapeznikova, \emph{Parabolic bundles
and the intersection cohomology of moduli spaces of vector bundles on
curves}, \arxiv{2502.20327v3}.
\bibitem{FT}
C.~Felisetti and O.~Trapeznikova, \emph{Intersection theory on singular
moduli spaces of vector bundles: a parabolic approach}, \arxiv{2603.01946v1}.
\bibitem{KL}
Y.-H.~Kiem and J.~Li, \emph{Desingularizations of the moduli space of
rank 2 bundles over a curve}, Math. Ann. \textbf{330} (2004), 491--518.
\doi{10.1007/s00208-004-0557-7}. \arxiv{math/0402447}.
\bibitem{Kim}
T.~Kim, \emph{Exact Stringy Denominators for Vector-Bundle Moduli over
Curves}, Hexagon, 16 December 2026.
\href{https://hexagonmath.org/2612.02775v1}{hexagon:2612.02775v1}.
\bibitem{NR}
M.~S.~Narasimhan and S.~Ramanan, \emph{Moduli of vector bundles on a
compact Riemann surface}, Ann. of Math. (2) \textbf{89} (1969), 14--51.
\doi{10.2307/1970807}.
\bibitem{MR}
M.~Reineke and S.~Mozgovoy, \emph{Intersection cohomology of moduli
spaces of vector bundles over curves}, Moduli \textbf{3} (2026), e9,
1--30. \doi{10.1017/S294976472610023X}. We use the numbering of
S.~Mozgovoy and M.~Reineke, \arxiv{1512.04076v3}.
\bibitem{MS}
D.~Maulik and J.~Shen, \emph{On the intersection cohomology of the
moduli of $\mathrm{SL}_n$-Higgs bundles on a curve}, J. Topol.
\textbf{15} (2022), 1034--1057. \doi{10.1112/topo.12250}.
\arxiv{2103.01285v3}.
\bibitem{Saito}
M.~Saito, \emph{Modules de Hodge polarisables}, Publ. Res. Inst.
Math. Sci. \textbf{24} (1988), 849--995.
\bibitem{MHM}
M.~Saito, \emph{Mixed Hodge modules}, Publ. Res. Inst. Math. Sci.
\textbf{26} (1990), 221--333.
\bibitem{SU}
M.~Satriano and J.~Usatine, \emph{A counter-example to Batyrev's
conjecture on the non-negativity of stringy Hodge numbers},
\arxiv{2607.19184v2}.
\bibitem{Tu}
L.~W.~Tu, \emph{Semistable bundles over an elliptic curve},
Adv. Math. \textbf{98} (1993), 1--26. \doi{10.1006/aima.1993.1011}.
\end{thebibliography}
\end{document}


\begin{center}
{\Large\bfseries Coefficient estimates for Theorem 2.2}\\[4pt]
Supplement to \emph{Negative stringy Hodge numbers for fixed-determinant bundle moduli}\\[3pt]
Taejun Kim
\end{center}
We retain the notation of Appendices D and E. In particular $r=2h$,
$g\ge2$ is even, $r\le s\le(r-1)g$, and $f,T$ are the two counts
in (E.2). Subscripts on scalar series denote coefficients, zero at
negative indices. Sections S1--S3 treat prime $h$. Their finite
inequalities can be reproduced by
\verb|python3 -B ancillary/verify.py --proof-only|.
Sections S4--S10 give the independent analytic argument for rank eight.

\section{Matching the two Hall terms}
Match labelled copies of the $W$-letters with those of $V$ in order.
An $s$-subset of cost $w$ with $a$ letters in the first $r-1$ types
has matched cost $w-\delta$, $\delta=2a-s$. It contributes $K_m$
to $T$ and $H_n$ to $f$, where
\[
 m=e-\binom{r-1}2-w,\qquad n=m+\delta-(r-1).
\]
Raising the first half of $W$ by one and lowering the second by one
gives $w+\delta\ge-M(g,a)$. Thus, for a contributing subset,
\[
 0\le m\le\delta-(r-2)-\big(M(g,s)-M(g,a)\big),\qquad n\ge2m-1.
\]
The difference in parentheses is at least $\min(s-a,(r-2)g-a)$.
For $r=4,6$ and $g,s\ge16$, both arguments exceed two if
$\delta\le r$, a contradiction. Hence $n\ge m+2$ in these cases.
For $r\ge10$, $\delta\le r-1$ would give $s-a\ge1$ and
$(r-2)g-a\ge((r-3)g-r+1)/2>1$. Thus $s-a=1$, $\delta=r-1$ and
$s=r+1$. But $(r-4)g\ge r+1$, so the last reduction is at least two.
Hence $n\ge m+1$.

To compare the scalar coefficients put
\[
 C=(1-t^{r-1})H=\prod_{d\in S}(1-t^d)^{-1},\quad
 G=\frac{\prod_{d\in S}(1+t^d)}{1-t^{r-1}},\quad
 H=C(t^2)G,\quad K=C(t)\frac{1+t^r}{1-t}.
\]
Here $S$ consists of $1,\ldots,r-2$ and $1,\ldots,r$ with one $h$
removed. Write $c_i=[t^i]C$, and $b=1$ for $r=4$, $b=2$ otherwise.
In $E=(1-t)^2 C$ each weight has at most $b$ colours. Removing a part
gives $E_i\le b\sum_{j=0}^{i-2}E_j=b(c_{i-2}-c_{i-3})$ for $i\ge1$.
Thus
\[
 c_i\le 2c_{i-1}+(b-1)c_{i-2}-bc_{i-3}\le(b+1)c_{i-1}.
\]
We have $G_1=2$, and $(G_3,G_5)$ equals $(4,6)$ in rank four and
is at least $(5,11)$ otherwise by expansion (for $r\ge10$ use just
$1,1,2,2,3,3,4,5$).
Also $G_j\ge3$ for $j\ge3$. Through $r$ use $j$ and $(j-1)+1$ with
either colour of one. At $r+1$ take $r$ and either one, or $r-1$ and $2$.
For higher indices subtract periods $r-1$.

For $m\ge3$ set $v_i=c_{m-i}$. Expanding, then using the recurrence
twice, gives
\[
 2H_{2m-1}-3K_m\ge -3v_0+v_1+
 \begin{cases}5v_2+9v_3\\7v_2+19v_3\end{cases}
 \ \ge\
 \begin{cases}-5v_2+12v_3&r=4,\\-6v_2+20v_3&r\ge6\end{cases}
 \ \ge 2v_3 .
\]
Indeed later multipliers are at least $2G_{2i-1}-6\ge0$.
Both $H,K$ retain a factor $(1-t)^{-1}$ and are nondecreasing. For $m=0,1,2$ use
$(K_0,K_1,K_2)\le(1,3,8)$, $(H_2,H_3,H_4)\ge(4,8,14)$ and,
for $r\ge10$, $(H_1,H_2,H_3)=(2,5,10)$. Thus $2H_n\ge3K_m$
except possibly at $(m,n)=(2,3)$ in high rank, where $4H_3=5K_2$.
Summing proves (E.4).

\section{One correction for prime \texorpdfstring{$h\ge5$}{h at least 5}}
Let $a_i$ be $H_i$ in rank ten. Then $H_i\ge a_i$ in rank $r$.
The weights in the rank-ten denominator are $1,\ldots,9$ twice
and $10$ once, with one $5$ removed. If a second colour of $h$ is
missing in higher rank, replace it by the spare colour of $5$ and
$h-5$ fixed ones. The new fives record the substitution.
Since $(1-t)^2H$ has nonnegative coefficients, the $a_i$ interpolate
linearly to a nondecreasing convex function, extended by zero
through $-1$. We use
\[
 (a_3,a_5,a_9,a_{12},a_{21})=(10,35,280,1044,26213).
\]
The ratios $a_i/(i+1)^2$ increase weakly from $i=5$. Indeed for
weights $1,1,2,2$ the coefficients at $2v-1,2v$ are
$v(v+1)(v+2)/3,(v+1)(v+2)(2v+3)/6$. Each successive ratio at
$i\ge1$ is at least $1+3/(i+2)$. This decreasing lower bound
survives nonnegative convolution and is at least $(i+1)^2/i^2$
for $i\ge6$.

\paragraph{Mean costs.}
In the sorted $V$-list the cost at position $i$ starting at zero is
$1-r+\lfloor i/g\rfloor+2\ind_{i\ge(r-1)g}$. Fix the first $A=s-u$
labels ($1\le u\le s$) and choose $u$ among the next $u+bg$, $b=1,2$. The increase
in the mean total floor cost over the cheapest subset is
\[
 d=\frac{bu}2+\frac{b(R(A)-R(A+u))}{2(u+bg)},\qquad
 R(x)=v(g-v),\quad v=x\bmod g.
\]
Indeed each available label has inclusion probability $u/(u+bg)$
and $2g\tau(x)=x(x-g)+R(x)$. Thus $d\le(b+1)u/2$ by the
$g$-Lipschitz bound on $R$, and $d\le bu/2+bg^2/(8(u+bg))$.

\paragraph{Through $(r-3)g$.}
Here $k=s-r\ge1$, $\Delta=2k+3$, and no label pays the extra two.
A subset of excess cost $q$ contributes $H_{\Delta-q}\ge a_{\Delta-q}$.
For either upper bound $d_0$ on $d$, Jensen's inequality gives
\[
 f\ge \Lambda=\binom{u+bg}u a_{\lfloor2k+3-d_0\rfloor}.
 \qquad\text{We need}\qquad
 8\Lambda>5B_*,\qquad B_*=2g(2g-1)\binom{k+2g-1}k .
\]
For $k\ge18$ take $b=2$, $u=k+2$, $d_0=3u/2$. With
$n=\lfloor k/2\rfloor\ge9$ one has
$a_n\ge(14/5)(n+1)^2>5(k+1)(k+2)/8$, while
$B_*/\binom{u+2g}u\le(k+1)(k+2)$ by cancellation.

For $1\le k\le17$ take $b=1$ up to $k=5$ and $2$ thereafter,
$u=\lfloor(4k+6)/(b+1)\rfloor\le k+10\le s$.
Evaluate $8\Lambda-5B_*$ at even $g=2,\ldots,24$ with the second
bound on $d$, then at $g=26$ with the first. The minima are
$600$ and $669768$, both at $k=1$ (\texttt{even\_prime.py}).
For $g\ge26$ the ratio with the first bound increases.
When $b=1$, the logarithmic derivatives in $\log g$ satisfy
\[
 \frac{g\Lambda'}{\Lambda}\ge\frac{26u}{26+13}=\frac{2u}3
 > k+2+1/51\ge\frac{gB_*'}{B_*}.
\]
For $b=2$ the ratio is proportional to
$\prod_{i=k}^u(2g+i)/((2g)^2(2g-1))$, with logarithmic derivative
at least $5\cdot52/(52+24)-3-1/51>0$ since $u-k\ge4$, $u\le24$.

\paragraph{The last $2g$ rows.}
Now $s>(r-3)g$. In genus two a cheapest subset gives
$f\ge a_{2r-8}>5(2r-7)^2>5r^2$ by the ratio bound at $12$.
The four terms of $I_2=[4]_t$ each fix both bracket degrees,
so the correction is at most $4h^2=r^2$.

For $g\ge4$ use $u=s$, $b=2$, so $d\le s$. Exactly $s-(r-3)g$
available labels cost two extra. Thus
\[
 f\ge\binom{s+2g}s a_{\lfloor Q\rfloor},\qquad
 Q=(r-3)g-2r+3-\frac{2s}{s+2g}(s-(r-3)g).
\]
The rank-two estimate used in (E.6) bounds the correction by
$B=(s/h)\binom{s+2g-1}s$ since $[h]_x(1+x^h)=[r]_x$.
Hence $5B/\binom{s+2g}s<2g$. If $r\ge14$ or if $r=10$ and $g\ge8$,
the integer $(r-7)g-2r+3$ lies between $\max(3,2g/3)$ and $Q$.
Convexity gives $a_i\ge3i$ for $i\ge3$.

Only $r=10$, $g=6,4$ remain. At $g=6$, $Q\ge42-17-24\cdot9/11>5$
and $a_5>12$. At $g=4$ take $u=s$, $b=1$. Since $29\le s\le36$,
the mean leaves at least $\Delta-s/2-2(s-32)_+\ge21$, giving
\[
 f\ge\binom{s+4}s a_{21},\qquad
 5B/\binom{s+4}s\le\frac{36\cdot41\cdot42\cdot43}{5\cdot6\cdot7}<a_{21}.
\]
This proves the required comparison with $f/5$.

\section{The block estimate for ranks four and six}
For $r=4,6$ start at $s=r$ and put $N=16$. By (E.6),
\[
 B_r\le P(s)[x^s]C(x)^g,\qquad
 P(s)=s/h,\qquad C(x)=(1+x)^2(1+x^2)^{r-2}.
\]
Indeed $l\le s/h$ and $[h]_x(1+x^h)=[r]_x=(1+x)[h]_{x^2}
\preceq(1+x)(1+x^2)^{h-1}$ coefficientwise.

\paragraph{Large $g$ and $s$.}
We prove $f>3P(s)C(x)^g x^{-s}$ at a positive $x$ for $g,s\ge N$,
so (E.4) suffices. For $g\le s$ take $x=(1+s/g)/r$. Write $U(n,l)$
for the number of $l$-subsets from $n$ copies of each $V$-type of
cost at most $-M(n,l)$. For $n\le l\le(r-1)n$ and $y=l\pm1$, set
$x_y=(n+y)/(rn)$. Test
\[
 \frac{f_r(n,l)x_y^l}{3P(l)C(x_y)^n}>1\quad(N\le n<N+10),\qquad
 \frac{U(n,l)x_y^l}{C(x_y)^n}>4\quad(n=10).
\]
Here $n$ counts copies and can be odd. By convexity of
$C(x)^n x^{-l}$ in $\log x$ the tests cover all $l-1\le y\le l+1$.
The counts and lower bounds on the two ratios, rounded down, are
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$r$&First tests&Minimum&Extension tests&Minimum\\\midrule
4&840&7.545&42&5.723\\
6&1660&1.860&82&8.797\\\bottomrule
\end{tabular}
\end{center}

Write $g=n_0+10k$, $N\le n_0<N+10$, $n_i=10$ for $1\le i\le k$.
Round $sn_i/g$ up or down to $l_i$ summing to $s$, rounding the
first up. This is possible since the fractional parts sum to an
integer. All $l_i/n_i$ lie in a common closed unit interval with
integer endpoints on which $M(n,l)/n$ is affine in $l/n$.
Thus $\sum M(n_i,l_i)=M(g,s)$. Concatenating subsets only increases
the available scalar index in the first block, so
\[
 f_r(g,s)\ge f_r(n_0,l_0)\prod_{i=1}^k U(10,l_i),\qquad
 P(s)/P(l_0)\le(1+10k/N)^{\deg P}\le4^k.
\]
Indeed $l_0\ge sn_0/g$ and $(1+10/N)^{\deg P}\le4$ in both ranks.
The tests at the common $x$ now suffice. For $g\ge s$, $M=(r-3)s$
is fixed, so $f_r(g,s)\ge(g/s)^s f_r(s,s)$ by binomial scaling.
Take $x=2s/(rg)$. Then $C(x)^g\le C(2/r)^s$ by convexity of
$\log C$ on $[0,2/r]$, since
$(r-2)(1-x^2)/(1+x^2)^2\ge1/(1+x)^2$ there.

\newpage
\paragraph{Remaining cases.}
Compute $Q=f-T-B_r$ from (E.2) and (E.6).
For each scalar factor $(1-t^d)^{-1}$ add the entry at $i-d$ to
that at $i$ in increasing order. For each letter $1+zt^w$ add the
entry at $(l-1,i-w)$ to that at $(l,i)$ in decreasing loss order.
Start both recurrences at the unit and convolve at the required cost.

For rank four at $g=2,4$ use (E.5)
and the rank-two formula preceding it, giving maxima $(1)$ and
$(6,8,18,8,6)$ from $l=2$, zero elsewhere. The twelve gaps have
minimum four. In the table below take even $g\ge g_0$ and
$s_0\le s\le(r-1)g$. Evaluate directly for $g<N$, $s>g$.
For each $s<N$ and $g\ge s$, $Q$ has degree at most $s$ in $g$
because $e$ is fixed and each letter consumes at least one loss.
Start at the least even $g\ge\max(g_0,s)$ and
take forward differences of orders zero through $s$ at step two.
They are positive, hence so are all later values by the Newton
expansion $Q(g+2m,s)=\sum_i\binom mi\Delta_2^iQ(g,s)$.
\begin{center}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$r$&$g_0$&$s_0$&Direct&Minimum&Differences&Minimum\\\midrule
4&6&4&100&200334&126&496\\
6&2&6&220&22&115&1178\\\bottomrule
\end{tabular}
\end{center}
For reproduction, \texttt{even\_bounds.py} shifts $V,W$ by $r-1,r-2$
and reads scalar convolutions at $(r-1)s+e-\binom r2$ and
$(r-2)s+e-\binom{r-1}2$. For $U(n,l)$ sum through $(r-1)l-M(n,l)$.
For $x_y=A/B$ clear the denominator using
$x_y^l/C(x_y)^n=A^lB^{(2r-2)n-l}/((A+B)^2(A^2+B^2)^{r-2})^n$.

\clearpage
\newcommand{\Is}{\mathcal I_s}
\newcommand{\Est}{E_{\mathrm{st}}}
\newcommand{\hst}{h_{\mathrm{st}}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\laa}{\lambda_s}

\section{Reduction to one coefficient in rank eight}\label{s:reduce}

We prove Lemma E.2 and its support consequence here, independently of
S1--S3. Let $C$ be a smooth connected complex projective curve of even
genus $g\ge2$, $M_n=\mathrm{SU}_C(n,\mathcal O_C)$ and $Y_8=M_8\times\mathbb P^3$.
The determinant is fixed as a point of the Picard variety, with only
the total determinant fixed on direct sums. For $q\ge p$ write
\[
 j=q-p,\quad s=7g-j,\quad b=28(g-1),\quad w=p-b,\quad D=63(g-1)+3,
 \qquad \tau(s)=\sum_{i=0}^{s-1}\lfloor i/g\rfloor .
\]
We will show that
$\hst^{p,q}(Y_8)=(-1)^{p+q}[u^pv^q]\Est(Y_8;u,v)$ is positive exactly when
\begin{equation}\label{r:support}
 8\le s\le7g,\qquad p_s\le p\le D-j-p_s,\qquad
 p_s=b+28-7s+\tau(s).
\end{equation}
Both endpoint values are $\binom g{s\bmod g}$ and all exterior
entries are zero. Transposition gives the other half.
Here $p_s=\mu(j)$ of Section~2.1, since deleting the $s$ largest
entries from $g$ copies of $1,\ldots,7$ leaves the $j$ smallest.

\paragraph{Which signs matter?}
Let $I_n$ denote the alternating intersection Hodge polynomial of $M_n$.
Put $[a]_x=1+x+\cdots+x^{a-1}$ and
\[
 P_n=t^{-(g-1)\binom n2}z^{g(n-1)}I_n(-tz,-1/z),\qquad
 A_n=[n/2]_tP_n\quad(n=2,4,8).
\]
Their coefficients are nonnegative. We use the Type~A divisor formula
and polynomiality of Section~2.1, the global vanishing and Hall identity
of Appendix~D, and projective intersection cohomology. Putting $t=uv$ and reversing the second digit polynomial as
in (E.1) gives
\begin{equation}\label{r:sum}
 t^{-b}z^{7g}\Est(Y_8;-tz,-1/z)=
 A_8+\sum_{a\in\{2,4\}}([a]_{-z}[a]_{-tz})^g A_{8/a}(t^a,-z^a).
\end{equation}
In particular $A_4=(1+t)P_4$ uses actual intersection cohomology.
The desired number is the coefficient at $z^st^w$. In either correction
the two digit sums $x,y$ from $[a]_z^g,[a]_{tz}^g$ and an inner
coefficient at $z^\ell t^i$ give
\begin{equation}\label{r:digits}
 s=a\ell+x+y,\qquad w=ai+y,\qquad \text{sign}=(-1)^{s+\ell}.
\end{equation}
Each digit pair fixes at most one inner coefficient. Count it with its
digit multiplicities. Write $N_s(w)$ and $P_s^+(w)$ for the sums of
these weights over negative and positive corrections, respectively,
and $C_s=N_s+P_s^+$. Thus $C_s$ measures support before cancellation.
With $\Is(w)=[z^st^w]A_8$ the answer is $\Is(w)+P_s^+(w)-N_s(w)$.

Swapping $x,y$ and taking $i$ to $\ell-4/a-i$ preserves the weight and
sign and reflects $w$ to $s-4-w$. The row $\Is$ is symmetric unimodal
about $(s-4)/2$ by duality and hard Lefschetz on $Y_8$.
For $9\le s\le7g$ our aim is to find $\laa\in\Z$ with
\begin{equation}\label{r:goal}
 C_s(w)>0\ \Longrightarrow\ w>\laa,\qquad
 \Is(\laa)>\max_{w\in\Z}N_s(w).
\end{equation}
Indeed both $w$ and its reflection then exceed $\laa$ wherever $C_s(w)>0$,
so $\Is(w)\ge\Is(\laa)>N_s(w)$. On every gap of $C_s$ the answer is
exactly $\Is(w)$. Only the identity term needs hard Lefschetz.

\paragraph{The endpoints.}
Write $D_i=1-t^i$, $d_i=\prod_{j=1}^iD_j$,
$d_0=1$, $B_j=(1+zt^{-j})(1+zt^{j+1})$ and $B=B_0$.
In (D.3) expand the logarithm in cyclic traces. For $m\mid n$ and
each ordered composition $i_1+\cdots+i_l=n/m$, with $i_{l+1}=i_1$,
the contribution to $A_n$ is
\begin{equation}\label{r:hall}
 \frac{(t^{n/2}-1)D_{2n}\mu_{\rm ar}(m)}{ml B^g}
 \prod_{v=1}^l
 \frac{(-1)^{i_v+1}X^{\binom{i_v}2}
       \prod_{j=0}^{i_v-1} B_j(X,Z)^g}
 {d_{i_v-1}(X)d_{i_v}(X)(1-X^{i_v+i_{v+1}})} ,
\end{equation}
where $X=t^m$, $Z=(-1)^{m+1}z^m$ and $\mu_{\rm ar}$ is the
M\"obius function. The trace supplies $1/l$, and
$B_0(X,Z)/B=[m]_{-z}[m]_{-tz}$ has nonnegative exponents.

Repeat each part $m$ times and again $a$ times for outer order $a$
(including $a=1$). For the resulting partition of eight, form the
decreasing list $R$ of all $k-1,\ldots,1$ from its parts $k$. Let
$M_R(s)$ sum the largest $s$ entries in $g$ copies of $R$, padded
with zeros. Expansion at $t=0$ gives
\begin{equation}\label{r:cost}
 w\ge\sum R-M_R(s).
\end{equation}
Indeed only negative letter costs can reduce the initial shift $\sum R$,
and a scaled letter can be relaxed to $am$ separate choices. This bounds
the support of the inner polynomial term by term, hence also the
unsigned corrections after the digits are chosen.

For $8\le s\le7g$ put $B_e=(5,4,3,2,1,1)$, $e=15-M_{B_e}(s)$.
If all parts are at most five, $R\le B_e$ entrywise after padding.
Indeed at level $j=2,\ldots,5$ the number $\sum_k(k-j)_+$ is at most
$6-j$, considering one or at least two contributing parts. The first
five entries of $\Delta=B_e-R$ decrease weakly since $R$ drops by
at most one, and $\Delta_1\ge1\ge\Delta_6$. Hence
\[
 M_{B_e}(s)-M_R(s)\ge2\sum_{i=1}^4\Delta_i\ge\sum_{i=1}^6\Delta_i .
\]
This gives $w\ge e+1$ for all such terms, in particular for all
corrections. The same bound holds for $(6,2)$, while $(6,1,1)$
starts at or after $e$.

The unsplit block has shift 28 and costs $-7,\ldots,-1,2,\ldots,8$,
each repeated $g$ times. The cheapest $s$ give
$w_0=p_s-b$ with multiplicity $\binom g{s\bmod g}$.
The first seven costs for $(7,1)$ are one higher and its shift is 21,
so it starts at $w_0+s-7$. Subtracting lists gives
$e-w_0=s+\min(s,5g)-13\ge3$. Thus $\Is$ fills precisely
$[w_0,s-4-w_0]$ with both endpoints unchanged by corrections.
Since $D-j=2b+s-4$, this proves the support assertion once
\eqref{r:goal} holds. For $s<8$ every term vanishes by Lemma D.1
and \eqref{r:digits}. At $s=8$ only $(a,\ell)=(2,4),(4,2)$ can
correct the identity, with $x=y=0$ and both signs positive.

We next bound the corrections, then choose $\laa$ and estimate the
identity coefficient. For $g\ge4$ we average over subsets of the
Hall letters, first in an initial segment (\ref{s:short}--\ref{s:middle})
and then in two groups (\ref{s:high}). Genus two uses $e$ directly
(\ref{s:two}).

\section{Equal residue sums in the two corrections}\label{s:roots}

Write $R_n(\ell)=\max_i[z^\ell t^i]A_n$ and take binomial coefficients
outside their range to be zero. We show that each Laurent row of $A_4$
is divisible by $[8]_t$ and each row of $P_2$ by $[4]_t$. Reduction of
the exponents modulo the respective order then gives a polynomial of
degree less than that order vanishing at all its nontrivial roots of
unity. Its coefficients are equal. Thus a single entry is at most
one eighth or one quarter of the row sum, by nonnegativity of the
original row.

\newpage
\paragraph{The seven Hall terms.}
Locally put $Y=(1+t)z/B$, $u=t+t^{-1}$, $x=u-2$, $A=1-2Y$.
Then $Q_i=B_i/B=1+xc_iY$ with
$(c_0,c_1,c_2,c_3)=(0,1,u+1,u(u+1))$. Also $B(t,-z)/B=A$
and $B_1(t^2,-z^2)/B^2=A-xuY^2$. Put $R=A_4/B^{3g}$ and
$V_0=4tx^2(u+1)^2(u^2-4)u$. We get
\begin{equation}\label{r:seven}
\begin{aligned}
 V_0R={}&4(Q_1Q_2Q_3)^g-4(u^2-2)(u+1)(Q_1Q_2)^g\\
 &-2(u^2-2)(u+1)^2Q_1^{2g}
   +4u^2(u^2-2)(u+2)Q_1^g-u^2(u^2-2)(u+1)^2\\
 &+x^2(u+1)^2A^g\big((u^2-2)A^g-2(A-xuY^2)^g\big).
\end{aligned}
\end{equation}
Indeed in \eqref{r:hall} the types $4,31,22,211,1111$ have
$1,2,1,3,1$ orderings. Order two gives $11,2$ with M\"obius
weight $-1$, and order four vanishes. To clear the scalars use
$D_1^2=tx$, $D_2^2=t^2(u^2-4)$, $D_3=t(u+1)D_1$,
$D_4=tuD_2$ and $[4]_{t^2}=t^3u(u^2-2)$.

Over $\Q(t)$, $R$ is polynomial in $Y$ and has no terms below degree
four by Lemma D.1, since $Y$ has $z$-order one. At $u^2=2$ we have
$x(u+1)=-u$, $Q_3=A$, $Q_1Q_2=A-xuY^2$, so the numerator cancels
and $V_0\ne0$. At $u=0$, holding $Y$ fixed, the three $Q_i$ for
$i=1,2,3$ are $A+uY,A-uY,1-2uY$ modulo $u^2$. The constants
$16A^{2g}$ and $-16A^{2g}$ cancel in \eqref{r:seven}, and the linear
coefficient is $8gYA^{2g-1}(1-A-2Y)=0$. This leaves a zero after
division by the simple factor $u$. Finally at $t=-1$ the coefficients
of $R$ have at most double poles since $u+2=(1+t)^2/t$.
The factor $Y^4$ supplies four zeros after substitution and $B$ is a
unit in $z$. This proves the divisibility for $A_4$.

\paragraph{Two bounds from the row sum.}
At $t=1$ first retain only degrees at least four in $Y$.
The first five terms supply $x^4$ against a denominator of order
three in $x$. The last line after division is
\[
 \frac{(u^2-4)A^{2g}+2A^g\big(A^g-(A-xuY^2)^g\big)}
 {4t(u^2-4)u}\ \longrightarrow\ \tfrac18 f(Y),
 \qquad f(Y)=A^{2g}+gY^2A^{2g-1}.
\]
Thus $A_4(1,z)=(1+z)^{6g}(f-[f]_{\le3})/8$ with $Y=2z/(1+z)^2$
and
\[
 [f]_{\le3}=1-4gY+g(8g-3)Y^2-\tfrac23g(2g-1)(8g-5)Y^3.
\]
For $0\le v\le1$ the absolute coefficients of $(1+z)^2(1-2vY)$
are bounded by those of $(1+z)^2$. Taylor's remainder for $A^m$
starting at degree $r$ is $\binom mr(-2Y)^r$ times the average of
$(1-2vY)^{m-r}$ with density $r(1-v)^{r-1}$. Use $r=4,2$ on the
two powers in $f$. After taking out $Y^4$ we have
$6g-8\ge2(2g-3)$, so both denominators clear. Including the factor
$1/8$ from residue sums yields
\begin{equation}\label{r:quartic}
 R_4(\ell)\le T_g\binom{6g-8}{\ell-4},\qquad
 T_g=4\binom{2g}4+g\binom{2g-1}2
 =\frac{g(g-1)(2g-1)(4g-3)}3 .
\end{equation}
Alternatively majorize $f$ by $1+gY^2$ after multiplying by
$(1+z)^{6g}$. For $4\le\ell\le3g$ the remaining negative quadratic
absorbs the linear term since
$2(2g-1)(\ell-1)(6g-\ell-1)\ge(6g-2)(6g-3)$, as seen at $\ell=4$.
The cubic and transposition $\ell\mapsto6g-\ell$ give
\begin{equation}\label{r:cubic}
 R_4(\ell)\le\frac{g(2g-1)(8g-5)}{12}\binom{6g-6}{\ell-3}.
\end{equation}

\paragraph{Rank two.}
The formula in the proof of Lemma 3.3 for even $g\ge4$ gives
\[
 P_2/B^g=\frac{(1+xY)^g-1}{x(1+t)}+\frac{A^g-1}{2(1+t)}.
\]
In genus two use $M_2\simeq\mathbb P^3$ directly, giving
$P_2=t^{-1}z^2[4]_t$. This agrees with the displayed expression,
which simplifies to $(x+2)Y^2/(1+t)$ at $g=2$.
At $-1$ cancellation through degree one
in $Y$ kills the pole, and at $\pm i$ we have $x=-2$.
This proves the second divisibility. At one the displayed quotient
tends to $(2gY+A^g-1)/4$. Majorizing $A^g$ after multiplication
by $(1+z)^{2g}$, or using Taylor's remainder starting at degree two,
gives respectively
\begin{equation}\label{r:two}
 R_2(\ell)\le\frac g4\binom{2g-2}{\ell-1},\qquad
 R_2(\ell)\le\binom g2\binom{2g-4}{\ell-2}.
\end{equation}
Summing over digit choices by \eqref{r:digits}, \eqref{r:quartic}
and the second bound in \eqref{r:two} gives
\begin{equation}\label{r:budget}
 N_s(w)\le C_s(w)\le B(g,s):=
 \left(T_g+\tbinom g2\right)[x^{s-8}](1+x)^{2g}(1+x^2)^{6g-8}.
\end{equation}
Indeed $[4]_x=(1+x)(1+x^2)$ and
$(1+x^4)^{2g-4}\preceq(1+x^2)^{4g-8}$ coefficientwise.

\section{Matching three Hall terms}\label{s:scalar}
Assume $g\ge4$ and $9\le s\le7g$. The position $e$ separated the
endpoints. We now need more of the unsplit term. Put
\begin{equation}\label{r:position}
\begin{aligned}
 B'&=(4,3,2,2,1,1),\qquad B'_0=(4,3,2,1),\\
 b_*&=\ind_{s\le15}\min(2,(s-3g)_+),\qquad
 M_*=M_{B'}(s)-b_*,\qquad \laa=e_*=9-M_* .
\end{aligned}
\end{equation}
Here $x_+=\max(x,0)$. For largest part $k\le5$ the counts of reductions
at levels $1,2,3,4$ are at most $6,4,2,1$, by summing $(k_i-j)_+$
at level $j$. Thus $R\le B'$ entrywise. The first slot saves at least
$(5-k)\min(g,s)$ in $M_{B'}(s)-M_R(s)$, and
$\binom k2+4(5-k)\ge10$. By \eqref{r:cost} this proves strict
separation when $b_*=0$.

If $b_*>0$ then $g=4$, $13\le s\le15$ and
$M_*\ge M_{B'_0}(s)$ since $M_{B'}(s)-M_{B'_0}(s)=s-3g$.
Types $(5,3)$ and $(4,4)$ have shifts $13,12>9+b_*$.
For all other types with $k=5$ the first four reductions are bounded
by $B'_0$ and the shift is at least ten. For the remaining $k=4$
or $k\le3$ the first two slots together save at least $2g$ or $3g$,
respectively, enough with the shift $\binom k2$. In particular every
unsigned correction starts strictly after $e_*$.

\paragraph{The common labels.}
Put
\[
 H=\frac{D_4}{d_7d_8},\qquad K=H[7]_t(1+t^8),\qquad
 J=\frac{1+t^8}{D_1^4D_2^3D_3^2D_4D_5^2D_6D_8}.
\]
For a list $V$ put $N_V=\prod_{v\in V}(1+zt^v)^g$. By \eqref{r:hall}
the terms $(8),(7,1),(6,2)$ together give
\[
 t^{28}HN_V-t^{21}KN_W-t^{16}JN_U,\qquad
 \begin{aligned}
 V&=(-7,\ldots,-1,2,\ldots,8),\\
 W&=(-6,\ldots,7),\\
 U&=(-5,-4,-3,-2,-1,-1,0,1,2,2,3,4,5,6).
 \end{aligned}
\]
For example $J=D_4D_{16}/(d_5d_6d_1d_2D_8^2)$ after the two
rotations cancel $1/2$. The last possible type $(6,1,1)$ is
nonnegative. Its scalar after the shift is
$D_4D_{16}/(d_5d_6D_1^2D_7^2D_2)$, where $D_4$ cancels and
$D_{16}/D_2=[8]_{t^2}$.

Match the same $s$ labelled slots $S$ in the three lists. Write
$V_S,W_S,U_S$ for the sums of costs, $c$ for the number chosen
from the last seven types, $d=s-2c$ and $\rho=U_S-W_S$.
At $e_*$ the net contribution is $H_\nu-K_m-J_n$ with
\[
 m=e_*-21-W_S,\qquad \nu=m+d-7,\qquad n=m+5-\rho .
\]
We claim
\begin{equation}\label{r:indices}
 m\le\min(2d-12,2d-12-c+b_*),\qquad
 n\le\rho-7-c,\qquad 2n\le m-2-c .
\end{equation}
Indeed $2U-W$ has first-half reductions $4,3,2,1,1$ after sorting,
bounded in total by $M_*$ even when $b_*>0$, and last-half costs
at least one. This proves both bounds on $n$.

For $W_S+2d$ the first half saves at most $M_{B'_0}(s-c)$,
the second at most $\min(c,g,3g-c)$ from $1,0,-1,\ldots,-5$.
The total is at most $M_{B'}(s)-c$. Up to $4g$ use the slopes
of $M_{B'}$, all at least two. From $4g$ to $6g$ use
$M_{B'}(s)=s+7g$ and $M_{B'_0}(s-c)\le s-c+6g$.
Beyond $6g$ use $M_{B'}(s)=13g$ and $M_{B'_0}(s-c)\le10g$.
When $b_*>0$ the slope of $M_{B'_0}$ is at least one up to $s$,
so the saving is also at most $M_{B'_0}(s)\le M_*$. This proves
\eqref{r:indices}.

\paragraph{The two subtractions.}
All three scalar sequences are nondecreasing by their unit factors,
and zero at negative indices. We will prove
\begin{equation}\label{r:scalar}
 8J_{\lfloor(m-2)/2\rfloor}\le K_m\quad(m\ge0),\qquad
 2H_{m+d-7}\ge3K_m\quad(d\ge10,\ 0\le m\le2d-12).
\end{equation}
Split off six factors from each series,
\[
 K^0=(D_1^3D_2^2D_3)^{-1},\quad
 J^0=(D_1^4D_2^2)^{-1},\quad H^0=(D_1^2D_2^2D_3^2)^{-1}.
\]
Averaging $K^0$ at $t,-t$ gives $(1+x)^3/((1-x)^5(1-x^3))$
for $x=t^2$. Thus
\[
 \sum_{i\ge0}(K^0_{2i+2}-8J^0_i)x^i
 =\frac{x\big((1-x)^2+x^2[4(1-x^3)+(1-x^4)+(1-x^6)]
            +3x^3+2x^4+3x^7\big)}
 {(1-x)^3(1-x^2)^2(1-x^3)} .
\]
This is coefficientwise nonnegative by $(1-x^a)/(1-x)=[a]_x$.
The remaining weights $3,4,5,5,6,6,7,8$ of $K$ are at most twice
the corresponding $2,3,3,4,5,5,6,8$ of $J$. Keeping these
multiplicities and the numerator choice leaves at least $2i+2$
for $K^0$ if the remaining $J^0$ index was $i$. This proves the
first assertion by monotonicity.

For $d\ge12$ encode multiplicity $a$ of weight eight in $K$ and
numerator choice $\epsilon\in\{0,1\}$ by $2a+\epsilon$ copies of
weight four without increasing cost. Match the resulting weights
$3,4,4,5,5,6,6,7$ to $4,5,5,6,6,7,7,8$ outside $H^0$, keeping
equal weights labelled. This is injective with cost ratio at most
$4/3$. For a remaining $K^0$ index $i\le m$, the available $H^0$
index is at least
\[
 m+d-7-\tfrac43(m-i)\ge\max(4i/3+1,3i/2-1)
\]
since $m\le2d-12$. It remains to compare six factors.

For $n,i\ge0$ put $X=n+6$ and $Y=i+5$. Partial fractions give
\begin{align*}
 H^0_n&\ge h(X)=\frac{6X^5-140X^3+539X}{25920}-\frac X{64}-\frac{2X}{81},\\
 K^0_i&\le k(Y)=\frac{6Y^5-100Y^3+279Y}{8640}+\frac Y{64}+\frac1{27}.
\end{align*}
The first fractions are the contributions at one, and at $-1$ we
get $(-1)^nX/64,(-1)^iY/64$. To verify, sum the polynomial terms
using $(t\partial_t)^j (1-t)^{-1}=\sum_{n\ge0}n^jt^n$ and
clear denominators. The remainders, for $Q=1+t+t^2$, are
\[
 \frac{1+t}{27Q^2}+\frac{2t+3}{27Q},\qquad \frac{1+t}{27Q}.
\]
The first gives $(2a+4,-a-2,-a-3)/27$ at $3a,3a+1,3a+2$,
and the second is bounded by $1/27$.

Now $25920h'(X)=30X^2(X^2-14)-506>0$ for $X\ge6$. For $0\le i\le12$,
$2099520(h(4i/3+7)-3k(i+5)/2)$ equals
\[
 -139i^5-915i^4+27300i^3+353160i^2+1250424i+842400>0
\]
since the negative terms cost at most $30996i^3$ and
$3696i^3\le44352i^2$. For $i=12+v$, $v\ge0$, the difference
$h(3i/2+5)-3k(i+5)/2$ equals
\[
 \frac{11v^5}{15360}+\frac{71v^4}{1536}+\frac{323v^3}{288}
 +\frac{1175v^2}{96}+\frac{57157v}{1080}+\frac{2327}{81}>0 .
\]
This proves the second inequality for $d\ge12$.

\paragraph{Short offsets.}
Only the following fixed Taylor coefficients are needed. They follow
by logarithmic differentiation,
$nH_n=\sum_{a=1}^n H_{n-a}\sum_{i\mid a}i\,\mathrm{mult}_H(i)$
using the denominator multiplicities of $H$. Multiplying by
$[7]_t(1+t^8)$ then gives $K$. We obtain
\begin{align*}
 (H_0,\ldots,H_{14})&=(1,2,5,10,19,34,60,100,164,260,405,616,925,1362,1982),\\
 (K_0,\ldots,K_{10})&=(1,3,8,18,37,71,131,230,393,650,1050).
\end{align*}
In particular $2H_{m+3}\ge3K_m$ through $m=8$ and
$2H_{m+4}\ge3K_m$ through $m=10$. This completes \eqref{r:scalar}
at $d=10,11$. Combining with \eqref{r:indices}, we obtain
\begin{equation}\label{r:quarter}
 H_\nu-K_m-J_n\ge H_\nu/4\qquad(d\ge10)
\end{equation}
since $K_m+J_n\le9K_m/8$. When $m<0$ both subtractions vanish.

Suppose $m\ge0$. For $d\le6$ we have $c-b_*\ge2$, impossible by
\eqref{r:indices}. For $d=9$ we have $m\le6$ and $H_{m+2}\ge9K_m/8$.
For $d=8$, $c-b_*\ge1$, so $m\le3$ and the only extra cost is at
most $J_0=1$ at $m=3$. The differences
$H_{m+1}-K_m-\ind_{m=3}$ are $1,2,2,0$.

For $d=7$ we have $c-b_*\ge2$ unless $s=9$, forcing $m=0$,
$n<0$ and $H_0=K_0$. At $s=9$, $c=1$. If $g\ge6$ then
$M_{B'}(9)-M_{B'_0}(8)\ge3$, so $m\le2d-12-(3-1)=0$.
At $g=4$ we have $m\le1$. Equality requires the eight cheapest
$W$-letters and one letter of cost one. Exactly four choices lose
$K_1-H_1=1$ each. Thus we may retain \eqref{r:quarter} on any selected
family with $d\ge10$ and discard the other subsets, allowing for
a total deficit of four at $(g,s)=(4,9)$.

\section{The first five losses after the edge}\label{s:short}
Assume $g\ge4$ and write $p_0=s-8$, $1\le p_0\le5$. We prove
\begin{equation}\label{r:small}
 \Is(e_*)>3g^{s-4}>N_s(w).
\end{equation}
At orders two and four put $\ell=4+i,2+i$, respectively.
The digit totals are $p_0-2i,p_0-4i$ and negativity requires $p_0+i$
odd. At order two a fixed odd total $h$ has multiplicity at most
$\binom{2g}h/2$ since the parity of the second sum is fixed and the
two sums interchange. Total two costs at most $\max(g^2,2\binom g2)=g^2$.
At order four a total $h\le5$ costs at most
$\binom{2g+h-1}h\le(3g)^h/h!$.

For even $p_0$ only $i=1$ occurs. By \eqref{r:quartic} the order-two
bound is $T_g(6g-8)g^{p_0-2}$. Only $p_0=4$ can add
$R_2(3)\le g^3$ by \eqref{r:two}. Hence
\[
 \frac{N_s(w)}{g^{s-4}}\le
 \frac{16(g-1)}{g^2}\left(1-\frac1{2g}\right)+g^{-5}<3,
\]
as the first term decreases from $21/8$. For odd $p_0$ use $i=0$,
with $i=2$ also possible at order two for $p_0=5$. The latter
costs at most $gT_g\binom{6g-8}2$. Thus
\[
 \frac{N_s(w)}{g^{s-4}}\le\frac83\frac{2^{p_0-1}}{p_0!}
 +\frac{3^{p_0}}{2g^2p_0!}
 +\ind_{p_0=5}\frac{48(g-1)}{g^3}<3.
\]
For $p_0=1,3$ use $g\ge4$ in the second term. At five the first
two sum to less than $1/2$ and the last is at most $9/4$.

\paragraph{Averaging the unsplit weight.}
Shift $V$ up by seven, giving $0,\ldots,6,9,\ldots,15$, each repeated
$g$ times. The index $\nu$ equals $7s-19-M_*$ less the chosen
cost. Interpolate $H_n$ linearly, including the zero values for
negative indices. This gives a nondecreasing convex function since
$(1-t)^2H$ has nonnegative coefficients.

Up to $s=4g$ the available cost $7s-19-M_*$ is
$3s-19+\tau(s)-(s-3g)_++b_*$. Choose an $s$-subset uniformly from
the first $N=s+kg\le7g$ slots. Its mean cost is $s\tau(N)/N$.
The mean index therefore satisfies
\begin{equation}\label{r:mean}
 \bar\nu\ge(3-k/2)s-19-(s-3g)_++b_* .
\end{equation}
Indeed $\tau(N)=\tau(s)+ks+g\binom k2$, and the excess over the
right side is $k[2g\tau(s)-s(s-g)]/(2N)$ with the bracket equal
to $r(g-r)$ for $r=s\bmod g$.

At $s=9$ take $k=1$. Then $d=9$, $m=\nu-2$ and $\nu\le8$.
The short expansions give $H_\nu-9K_{\nu-2}/8\ge2\nu-1$
through $\nu=8$, also for negative indices. Since $\bar\nu\ge7/2$,
even allowing for the four exceptional choices outside this family,
\[
 \mathcal I_9(e_*)\ge6\binom{g+9}9-4.
\]
For $10\le s\le13$ take $k=2$. Then $d=s$ and $\bar\nu\ge2s-19$.
By \eqref{r:quarter}, Jensen's inequality and
$(H_1,H_3,H_5,H_7)=(2,10,34,100)$,
\[
 \Is(e_*)\ge\tfrac14\binom{2g+s}s H_{2s-19}
 \ge\tfrac12\binom{2g+s}s(7/2)^{s-10}.
\]

To compare these bounds with $3g^{s-4}$ use weighted AM--GM,
\[
 ag+i\ge(ag_0+i)(g/g_0)^{ag_0/(ag_0+i)} .
\]
For $a=1$, $g_0=6$, $s=9$ and for $a=2$ with $(g_0,s)=(4,10)$ or $(8,13)$, the sums
$\sum_{i=1}^s ag_0/(ag_0+i)$ lie respectively in
$(5,11/2)$, $(6,7)$ and $(9,10)$ by addition. Thus
$\binom{g+9}9/g^5\ge\binom{15}9\sqrt{2/3}/6^5>13/25$
and $6(13/25)-4/4^5>3$. For the other range divide the last
lower bound by $g^{s-4}$. The successive ratio
$(7/2)(2g+s+1)/(g(s+1))$ decreases, so the minimum is at an endpoint.
Using $g_0=4,8$ there gives lower bounds
\[
 \frac{\binom{18}{10}}{2\cdot4^6}>3,\qquad
 \frac{(7/2)^3\binom{29}{13}}{4\cdot8^9}>3 ,
\]
where a factor $1/2$ at $s=13$ allows for $4\le g<8$.
This proves \eqref{r:small}.

\section{Intermediate losses}\label{s:middle}
Assume $g\ge4$ and $14\le s<4g$. We compare the bound
\eqref{r:budget} per subset with the weight retained in
\eqref{r:quarter}. All terminating decimals below are exact rationals.

\paragraph{A lower bound for the scalar series.}
The twelve nonunit costs in $H$ sum to 58 and have mean $A=29/6$.
Group their multiplicities by total count $q$. Average over weak
compositions of $q$ into twelve slots. The two unit factors supply
the convex function $(n+1-\mathrm{cost})_+$, so Jensen and linear
interpolation give
\[
 H_n\ge L(n)=\sum_{q\ge0}\binom{q+11}{11}(n+1-Aq)_+ .
\]
Between knots $n_j=Aj-1$ the function $L$ is affine. Summing the
binomials twice gives $L(n_j)=A\binom{j+12}{13}$, with successive
ratio $(j+13)/j$ for $j\ge1$. We use
\begin{equation}\label{r:knots}
\begin{aligned}
 L(n)&\ge100(7/5)^{n-11}          &&(5\le n\le23),\\
 L(n)&\ge7(4/3)^{n-1}             &&(6\le n\le23),\\
 L(n)&\ge120(123/100)^{n-11}      &&(11\le n\le81),\\
 L(n)&>88\cdot10^{-6}[2(n+19)]^4 &&(n\ge21).
\end{aligned}
\end{equation}
\newpage
The ratio of the knot values to any exponential is log concave.
Thus for the first two bounds compare at the endpoints and the
extreme interior knots using $L(5)=20$, $L(6)=33$, $L(23)=11200$,
$L(n_2)=14A$, $L(n_4)=560A$ (cube at the fractional arguments).
For the third, $L(11)=280$ and $L(n_3)=105A>120(1.23)^3$.
Extend to $n_{17}<82$, where
$A\binom{29}{13}>320\cdot10^6>120(1.23)^{71}$ by $(1.23)^{10}<8$.
For the fourth use $L(21)=7560$ and $L(n_5)=2380A$.
For $j\ge5$ the knot ratio exceeds $(1+1/j)^4$, an upper bound
for the growth of the fourth power. Convexity of each right-hand
side fills the intervals between the comparisons.

\paragraph{Upper bound per subset.}
For $k=3,4$ set $N=s+kg$. We claim
\begin{equation}\label{r:per}
 \frac{B(g,s)}{\binom Ns}\le
 \begin{cases}
 U(s)=\dfrac{(s-7/2)^4}{14000}
       \exp\!\left(\dfrac{(s-8)^2}{12(s+15)}\right)& k=3,\\[4pt]
 22\cdot10^{-6}s^4 & k=4.
 \end{cases}
\end{equation}
The palindromic polynomial $(1+x)^2(1+x^2)^5$ has coefficients
$1,2,6,10,15,20,20$ through the middle, so is bounded coefficientwise
by $(1-x)^{-3}$. Multiplying by $1+x^2\preceq(1-x)^{-1}$ gives a
fourth power bound. Thus the polynomial in \eqref{r:budget} is
bounded by $(1-x)^{-kg}(1+x^2)^a$, where $a=(g-8)_+$ for $k=3$
and zero for $k=4$. At $p_0=s-8$ the backward coefficient ratios of
$(1-x)^{-kg}$ are at most $p_0/(kg+p_0-1)$. The extra factor therefore
increases the bound by at most $\exp(ap_0^2/(kg+p_0-1)^2)$.
For $a>0$ use $(3a+s+15)^2\ge12a(s+15)$.

Writing $(v)_i=v(v-1)\cdots(v-i+1)$, the ratio before this increase
is bounded by
\[
 (T_g+\tbinom g2)\frac{kg(s)_8}{(kg+s)_9}
 \le\frac8{3k^4}\frac{(kg-1)^5(s-7/2)^8}{(kg-1+s-7/2)^9}.
\]
Indeed $(s)_8\le(s-7/2)^8$ and
\[
 \frac{T_g+\binom g2}{(8/3)g^4}
 =1-\frac9{4g}+\frac{29}{16g^2}-\frac9{16g^3}
 \le1-\frac5{kg}\le(1-1/(kg))^5 .
\]
For $y=kg+s-4\ge22$, pairing denominator factors about $y$ gives
at least $y^9(1-30/y^2)\ge(y-1/2)^9$, by
$(1-1/(2y))^9\le1-9/(2y)+9/y^2$. Finally $v^5/(1+v)^9$ on
$v\ge0$ has maximum $5^5 4^4/9^9$ at $5/4$. Take
$v=(kg-1)/(s-7/2)$ to obtain \eqref{r:per}.

\paragraph{The comparison.}
Through $s=80$ take $k=3$. Every chosen subset has $c=0$.
For $s=14,15$ the shift $b_*$ in \eqref{r:mean} gives
$\bar\nu\ge s/2-5$. We have $H_2=5$, $H_{5/2}=15/2$, while
$U(14)<1$, $U(15)<3/2$ by $e^x\le(1-x)^{-1}$ for $0\le x<1$.
For $s\ge16$ we have $g\ge6$, so $(s-3g)_+\le\min((s-18)_+,s/4)$.
The resulting lower arguments for $\bar\nu$ are
\[
 3s/2-19\ \ (16\le s\le18),\qquad
 s/2-1\ \ (18\le s\le24),\qquad
 5s/4-19\ \ (24\le s\le80).
\]
At these arguments use the first bound of \eqref{r:knots} on the
first two intervals and the third bound on the last. To compare
with $4U(s)$, observe that
\[
 (\log U)'=\frac4{s-7/2}+\frac1{12}\left(1-\frac{529}{(s+15)^2}\right)
\]
decreases since $(s+15)^3/(s-7/2)^2>529/24$. At 16 it is below
$\tfrac32\log(7/5)$. At 24 it lies in $(.249,.250)$, above
$\tfrac12\log(7/5)$ and below $\tfrac54\log(1.23)$, using
$2(x-1)/(x+1)\le\log x\le x-1$ for $x\ge1$.
Thus the ratios of the three lower bounds to $4U$ have minima
at $16,24,24$, respectively. There
\[
 U(16)<3<25(7/5)^{-6},\qquad U(24)<25<30 .
\]
For the latter, at $x=64/117$ use
$e^x\le1+x+x^2/2+x^3/(6(1-x/4))<1.8$.
This proves $H_{\bar\nu}>4U(s)$.

For $s\ge80$ take $k=4$. Here $c\le(s-3g)_+$, so $d\ge s/2$.
First extend the consecutive costs $\lfloor i/g\rfloor$ to all
$s+4g$ slots, starting at $i=0$. Formula \eqref{r:mean} still holds
for these auxiliary costs. The actual list adds two on the last
$(s-3g)_+$ slots, increasing the mean cost by
$2s(s-3g)_+/(s+4g)\le(s-3g)_+$. Thus
\[
 \bar\nu\ge s-19-2(s-3g)_+\ge s/2-19\ge21,\qquad
 H_{\bar\nu}\ge L(s/2-19)>88\cdot10^{-6}s^4 .
\]
In both ranges \eqref{r:quarter}, Jensen and \eqref{r:per} now give
$\Is(e_*)\ge\frac14\binom Ns H_{\bar\nu}>B(g,s)\ge N_s(w)$.

\section{High losses}\label{s:high}
For $g\ge4$ and $4g\le s\le7g$ put
\[
 u=s/g,\qquad E(u)=8\log 2-(7-u)^2/13,\qquad M_*=\min(s+7g,13g).
\]
We bound both sides on the same exponential scale.

\paragraph{The corrections.}
Take $x=e^{-2(7-u)/13}\in[3/5,1]$ since $\log(5/3)\ge1/2$. Then
\[
 (1+x)^{2g}(1+x^2)^{6g}x^{-s}\le e^{gE(u)}.
\]
Indeed for $x=e^{-b'}$ the logarithm per genus is at most
$8\log2-b'(7-u)+13(b')^2/4$ by $\cosh v\le e^{v^2/2}$.
At order two the digit sums have prescribed parities by \eqref{r:digits}.
Each parity sum at $x$ is bounded by
$(1+4^{-g})(1+x)^g/2\le.51(1+x)^g$. Apply \eqref{r:cubic}
and the first bound in \eqref{r:two}, using $[x^s]G\le x^{-s}G(x)$
for nonnegative coefficients. Relative to the left side above,
orders two and four cost at most
\[
 .51^2\frac{g(2g-1)(8g-5)}{12}
 \left(\frac{x}{1+x^2}\right)^6,\qquad
 \frac g4\frac{x^4}{(1+x^4)^2}
 \left(\frac{1+x^4}{(1+x^2)^2}\right)^{2g},
\]
respectively. The last ratio decreases on $[3/5,1]$ from
$353/578<5/8$ at $3/5$. Consequently
\begin{equation}\label{r:highupper}
 \frac{C_s(w)}{e^{gE(u)}}\le
 .51^2\frac{g(2g-1)(8g-5)}{12\cdot64}
 +\frac g{16}(5/8)^{2g}
 <\begin{cases}.27 & g=4,\\ .006g^3 & g\ge6.\end{cases}
\end{equation}
For the second range divide by $g^3$ and use
$.51^2/48+(5/8)^{12}/576<.006$.

\paragraph{Two groups of letters.}
Let $F_+$ be the unsplit weight at $e_*$ from $d\ge10$, so
$\Is(e_*)\ge F_+/4$ by \eqref{r:quarter} and the short offsets.
Choose $a$ entries among the $7g$ shifted costs $9,\ldots,15$
and $k=s-a$ among the $7g$ costs $0,\ldots,6$. The mean index is
\begin{equation}\label{r:highmean}
 m(a)=7s-19-M_*-3s-9a=3s-7g-19-9a+(s-6g)_+ .
\end{equation}
For $s-2a\ge10$ this class contributes at least
$\binom{7g}k\binom{7g}a H_{m(a)}$ to $F_+$ by Jensen.

\subsection{Genus four}
Here the mean alone can be small. We also use the variance.
First, for integers $0\le h\le6$, $j'\ge0$,
\begin{equation}\label{r:square}
 H_{1+h+j'}\ge (j')^2(4/3)^h .
\end{equation}
For $6\le n=1+h+j'\le23$ this follows from the second bound of
\eqref{r:knots} since $(j')^2(3/4)^{j'}<7$ by successive ratios
(the maximum is at seven). For $n\le5$ keep the units, a single
two or three, or two twos in $H$. This gives
\[
 H_n\ge n+1+2(n-1)_++2(n-2)_++3(n-3)_+\ge(n-1)^2.
\]
If $j'>0$, then $2\log(1+h/j')\ge2h/(h+j')\ge h/2$ here.
For $n\ge24$ put $q=\lfloor(n+1)/A\rfloor\ge5$ with $A=29/6$.
Then $L(n)\ge A\binom{q+12}{13}>A^2(q+1)^2(4/3)^6$ by the value
at five and $(q+13)/q>((q+2)/(q+1))^2$. This suffices since $j'<A(q+1)$.

Write $s=16+3a+r$ with $0\le r\le2$ by division. Then
$k=16+2a+r$, $d=16+a+r$ and $m(a)\ge1+3r$.
Reversal in each group makes the fluctuation about $m(a)$ symmetric.
Each population has variance four, so distinct draws within a group
have covariance $-4/27$ by constancy of the total. The groups are
independent. Thus the fluctuation has variance
\[
 \frac4{27}\big(k(28-k)+a(28-a)\big)\ge\frac{4\cdot171}{27}>25 .
\]
Indeed the bracket is concave on the convex hull with vertices
$(a,r)=(0,0),(0,2),(3,2),(4,0)$. Apply \eqref{r:square} to
nonnegative fluctuations with $h=3r$. Symmetry gives
\begin{equation}\label{r:gfour}
 F_+\ge\frac{25}2(4/3)^{3r}\binom{28}{16+2a+r}\binom{28}a
 >1.08\,e^{4E(u)}.
\end{equation}

For strictness divide the middle expression by $e^{4E(u)}$.
The logarithm of the ratio is discretely concave separately in
$a,r$. Indeed the centered second difference satisfies
\[
 \Delta^2\log\binom Nj
 =-\log(1+1/j)-\log(1+1/(N-j))\le-4/(N+2)
\]
by $\log(1+1/j)\ge1/(j+1)$. Step two multiplies this bound by
four by summing adjacent differences with weights $1,2,1$.
The negative curvatures have magnitudes at least $20/30,4/30$,
exceeding the positive contributions $18/52,2/52$.
Take endpoints in $r$ first, then along $r=0,2$ in $a$.
At the four vertices above, including both prefactors, we have
\[
 \frac{25}{2\cdot2^{32}}\big(30421755,\ 13123110(4/3)^6,\
 67076100(4/3)^6,\ 419225625\big)
 >(.088,.21,1.09,1.09)
\]
componentwise. The remaining exponential multipliers at the first two
are $e^{36/13}>13$, $e^{25/13}>6$, by $e>2.7$ and the quadratic
Taylor lower bound on the fractional part. The last two are at least
one. This proves \eqref{r:gfour}.

\subsection{Even genus at least six}
Write $b_N(x)$ for the log-linear interpolation of $\binom Nl$
between consecutive integers in $[0,N]$. Take
\[
 a=(s-4g)/3+g/2-3,\qquad k=s-a .
\]
For $i\in\{\lfloor a\rfloor,\lceil a\rceil\}$ choose $i$ entries
from the last group. These classes exist since
$0\le a\le3g/2-3$ and $0\le k\le11g/2+3\le7g$. As $3a$ is integral,
\begin{align*}
 s-2i&\ge s/3+5g/3+6-4/3>10,\\
 m(i)&=g/2+8+g(u-6)_++9(a-i)\ge11+6(u-6)_++9(a-i).
\end{align*}
The rightmost lower argument lies in $[5,23]$. Apply monotonicity
and the first bound in \eqref{r:knots} there. The sum over disjoint
classes is at least their weighted geometric mean with mean $i=a$.
For integral $a$ take the single class once. The terms $9(a-i)$
cancel in the exponent, giving
\begin{equation}\label{r:G}
 F_+\ge G_g(u):=100(7/5)^{6(u-6)_+}b_{7g}(k)b_{7g}(a).
\end{equation}
We estimate the right side for real $4\le u\le7$, substituting $s=gu$.

For integral endpoints $l,r$, $\log b_N(x)$ lies above its chord
on $[l,r]$ by at least
\begin{equation}\label{r:chord}
 \frac{\kappa}2\big((x-l)(r-x)-\{x\}(1-\{x\})\big),\qquad
 \kappa=4/(N+2).
\end{equation}
At integers subtract the concave quadratic of curvature $-\kappa$
and use the second difference bound above. Linear interpolation gives
the fractional error, where $\{x\}$ is the fractional part.

At $g=6$ the arguments are $4u+8,2u-8$. At $u=4,6,7$ the values of
$G_6/2^{48}$ are
\[
 \frac{100}{2^{48}}\left(\binom{42}{24},\
 \binom{42}{32}\binom{42}4,\ (7/5)^6\binom{42}{36}\binom{42}6\right)
 >(1/8,50,70).
\]
Thus $G_6/e^{6E}>7$ at these points since
$e^{54/13}>2.7^4(1+2/13)>60$. On the two intervening intervals
the prefactor has affine logarithm. In \eqref{r:chord} the combined
quadratic coefficient $10\kappa$ exceeds $6/13$ and the two fractional
errors cost at most $\kappa/4=1/44$ in the logarithm. Therefore
$G_6/e^{6E}\ge7e^{-1/44}>13/2$.

Vandermonde gives $b_{N+M}(x+y)\ge b_N(x)b_M(y)$ even for real
arguments. On a uniform unit interval round $x$ up on $[0,\{x\})$,
$y$ up on $[1-\{y\},1)$, and down elsewhere. Their sum also rounds
$x+y$ to an adjacent integer. Apply the integral inequality and
average logarithms. At fixed real $u$ this yields
\begin{equation}\label{r:step}
 \frac{G_{g+2}(u)}{G_g(u)}\ge
 b_{14}((4u+5)/3)b_{14}((2u-5)/3)\ge 2e^{2E(u)} .
\end{equation}
For the second inequality apply \eqref{r:chord} as $u$ runs from
four to seven. Write $z=u-4$. Both arguments are integral at the
ends and their slopes sum to two. Thus the fractional error factors
sum to at most
$\min(2z,2(3-z),1/2)\le(8/11)z(3-z)$ by splitting at
$\min(z,3-z)=1/4$. The net quadratic coefficient for the log ratio
is at least $(20/9-8/11)/8-2/13>0$. At the endpoints,
\[
 \binom{14}7\binom{14}1 e^{18/13}>2^{17},\qquad
 \binom{14}{11}\binom{14}3=132496>2^{17},
\]
using $e^{18/13}>2.7(1+5/13)$. This proves \eqref{r:step}
without requiring integral $gu$ at intermediate genera.

Finally $2^{(g-6)/2}\ge g^3/256$ at six and eight and thereafter
by $(1+2/g)^3<2$ for $g\ge8$. Hence
$F_+\ge(13/512)g^3 e^{gE(u)}>.024g^3 e^{gE(u)}$.
Together with \eqref{r:highupper} and \eqref{r:gfour} this proves
$\Is(e_*)\ge F_+/4>C_s(w)\ge N_s(w)$ throughout the high range.

\newpage
\section{Genus two and conclusion}\label{s:two}

Let $g=2$, $9\le s\le14$. At order two both digit sums have
prescribed parities, each of weight two in $1+2x+x^2$. For even $s$
only $\ell=5,7$ can contribute negatively, and
$R_4(5)=R_4(7)\le40$ by \eqref{r:quartic} and transposition.
Thus the cost is at most $4\cdot40$. For odd $s$ only $\ell=4,6$
can contribute negatively. The digit total is one or three as
determined by $s\bmod4$, of weight at most two for the prescribed
parities. Here $R_4(4)\le10$, $R_4(6)\le60$ and only $\ell=4$
is possible at nine. At order four both residues are fixed modulo
four, each of weight four in $[4]_x^2$, and $P_2=t^{-1}z^2[4]_t$.
Consequently $N_9(w)\le36$ and $N_s(w)\le176$ for $10\le s\le14$.

Take $\laa=e=15-M_{B_e}(s)$ from \ref{s:reduce}.
The $(6,2)$ term is absent and $(6,1,1)$ is nonnegative.
Match $V,W$ as in \ref{s:scalar}, now with
$m=e-21-W_S$, $\nu=m+d-7$. For $m\ge0$ we have
\[
 m\le d-6,\qquad
 m\le m_0-c-\sum_{i=s-c}^{s-1}(6-\lfloor i/2\rfloor),
 \qquad m_0=\min(s-6,4).
\]
Indeed the reductions of $W_S+d$ are bounded by $B_e$.
The cheapest $s$ letters of $W$ save $\min(s,10)$ more than
$M_{B_e}(s)$, giving $m_0$. Keeping just the cheapest $s-c$ of
these and charging at least one per last-half letter gives the
second inequality.

If $d\le7$ then $s-c\le10$. For $c\ge3$ the sum is at least two,
forcing $m<0$. For $c=2$ we have $s\le11$, so it is at least
$2+1=3$, again impossible. For $c=1$ we must have $s=9$, with
$m\le3-1-2=0$. Thus only $d=7,m=0$ remains here, with $H_0=K_0$.
At $d=8$, $m\le2$ gives $H_{m+1}\ge K_m$. At $d\ge9$, $m\le4$
gives $H_{m+2}\ge3K_m/2$ and $H_{m+3}\ge5K_m/2$ by the short
expansions in \ref{s:scalar}. For $m<0$ the subtraction vanishes.

We may therefore discard all pairs with $c>0$. For $c=0$ we retain
at least a third of the unsplit weight at nine and three fifths
thereafter. The cheapest subset has index $m_0+s-7$, equal to
five at nine and $s-3$ thereafter. At nine and eleven a level
is half full. There are two cheapest subsets and four of cost one
more, obtained by moving the single letter up or filling its vacancy
from the preceding full level. At ten and twelve there are $2\cdot2$
moves across the full cutoff. Thus
\[
 \mathcal I_9(e)\ge(2H_5+4H_4)/3=48>36 .
\]
For $10\le s\le12$ the bound is
$\Is(e)\ge3(H_7+4H_6)/5=204>176$.
At thirteen and fourteen just one cheapest subset gives
$\Is(e)\ge3H_{10}/5=243>176$.

\paragraph{Conclusion.}
This proves \eqref{r:goal} in genus two. For even $g\ge4$,
Sections \ref{s:short}--\ref{s:high} prove it successively up to
$s=13$, up to $4g-1$ and through $7g$. The reflection and endpoint
argument in \ref{s:reduce} now proves \eqref{r:support}, including
both endpoint values. The strict comparison needed throughout is
with the negative contributions before cancellation.\hfill$\square$